\documentclass[10pt,a4paper]{article}
\usepackage[hmargin=25.5mm,vmargin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs,enumitem,aliascnt}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\setlist{leftmargin=1.8em,itemsep=2pt,topsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Xizhi Liu},pdftitle={Taylor expansions and finite flag algebra proofs},
    pdfsubject={MSC 2020: 05C35, 05C65, 13J30, 90C22},
    pdfkeywords={Flag algebras, Taylor expansions, sums of squares, Tur\'an density, degree stability, edit stability}}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\mm}{\mathfrak m}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\T}{\mathcal T}
\newcommand{\Z}{\mathcal Z}
\newcommand{\F}{\mathcal F}
\newcommand{\Forb}{\operatorname{Forb}}
\newcommand{\cyc}{\mathrm{cyc}}

\title{\Large\bfseries Taylor expansions and finite flag algebra proofs}
\author{\normalsize Xizhi~Liu\thanks{School of Mathematical Sciences, University of Science and Technology of China, Hefei, China.\newline
    Email \href{mailto:liuxizhi@ustc.edu.cn}{\texttt{liuxizhi@ustc.edu.cn}}.}}
\date{\today}

\begin{document}
\maketitle
\begin{abstract}
Can one decide whether a sharp density inequality has a finite flag algebra proof by examining its Taylor expansion at the extremal constructions? For blow-ups of a fixed template with finitely many optimal weightings, all of full support, it suffices to test whether the deficit is a sum of squares through a prescribed degree at each optimum. For a finite union of blow-up classes, agreement with a single certificate to sufficiently high order suffices even for nonisolated optima.

For degree-stable Tur\'an problems with all optimal weightings of full support, a finite proof on the blow-ups extends to the whole forbidden class. For triple systems these hypotheses always give a finite proof. We show that edit stability alone does not suffice, even for triple systems with a unique extremal limit given by a blow-up of a finite simple triple system. In our example a finite certificate agrees with the deficit to any prescribed order, yet every finite flag bound exceeds the Tur\'an density, even with all available disjoint multiplicativity equations.

All proofs were obtained by GPT 6.3.
\end{abstract}

{\small
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 05C35. Secondary 05C65, 13J30, 90C22.

\noindent\textbf{Keywords.} Flag algebras, Taylor expansions, sums of squares, Tur\'an density, degree stability, edit stability.
\par}

\section{Introduction}

Keevash~\cite[Section~7]{kee} asked whether flag algebras can solve every hypergraph Tur\'an problem. Pikhurko~\cite[after Question~29]{pik} asked whether every valid rational upper bound on the Tur\'an density of a finite family has a finite proof in Razborov's Cauchy--Schwarz calculus.

Suppose that we know the Tur\'an density of a forbidden family and can describe all nearly extremal hypergraphs. When does this information suffice to prove the sharp upper bound by finitely many standard flag algebra inequalities?

In a sharp proof every averaged flag square vanishes at every extremal construction. Changing a small proportion of the edges can impose further restrictions on the squares. Pikhurko and Vaughan~\cite{pv} used this observation for phantom edges. Wang~\cite{wang} used a squared-distance identity for two overlapping samples to obtain a sharp bound for $K_5^{(4)}$ on eight vertices. For the tetrahedron problem, a third-order obstruction already rules out a finite proof of the conjectured bound by the standard flag algebra inequalities~\cite{tetra}.

To see where Taylor expansions enter, consider the complete tripartite triple system with class proportions $x,y,z$. Its limiting edge density is $6xyz$. Moving a proportion $t$ of the vertices from the first class of the balanced construction to the second costs exactly
\[
 \frac29-6\left(\frac13-t\right)\left(\frac13+t\right)\frac13=2t^2.
\]
In a sharp proof the contributions of the flag squares along this line must add up to $2t^2$. Varying all three proportions requires the \emph{same} squares to give the correct mixed coefficients in every direction.

How many Taylor coefficients do we need to check? If we can match them through any prescribed degree, using different squares each time, must there be a single finite proof?

Consider a Tur\'an problem for triple systems in which a blow-up of a fixed finite template attains the maximum and every optimal weighting gives positive mass to every part. We obtain a finite proof under degree stability. This means that every sufficiently large allowed triple system with normalized minimum degree above a threshold slightly below the Tur\'an density lies in a blow-up. If we assume only edit stability, so that every nearly extremal triple system is close to a blow-up in edit distance, the answer can be negative even when the extremal limit is unique. We first consider what can be proved on the blow-ups themselves.

\subsection{Taylor criteria for blow-ups}

An $r$-graph is a simple $r$-uniform hypergraph. A \emph{template} $T$ on $[k]$ is a symmetric function $[k]^r\to\{0,1\}$. A coloring of a vertex set by $[k]$ gives a \emph{blow-up} of $T$ by taking as edges precisely the $r$-sets whose colors are accepted by $T$. We allow empty classes. A template may accept tuples with repeated colors. If it accepts none of them we identify it with a simple $r$-graph. Throughout, $\HH(T)$ consists of the blow-ups with the colors forgotten. A template is \emph{reduced} if its rows $T(i,\cdot)$ are pairwise distinct. Identical rows may be merged without changing $\HH(T)$.

Let $p$ be a real linear combination of induced densities of $r$-graphs. We call such a function a \emph{local statistic}. On coloring the vertices independently according to $x\in\Delta_T\coloneqq\{x\in\R_{\ge0}^k\colon \sum_i x_i=1\}$, the expected value $p_T(x)$ of $p$ is a polynomial. For example, for the edge density,
\[
               p_T(x)=\sum_{i_1,\ldots,i_r\in[k]}T(i_1,\ldots,i_r)x_{i_1}\cdots x_{i_r}.
\]
For a sharp limiting upper bound $\alpha$ we write $f\coloneqq\alpha-p$ and call $f$ the \emph{deficit}. A finite flag algebra proof of the bound is an identity expressing $f$ as a sum of averaged flag squares and nonnegative multiples of induced densities in the class under consideration. We give the precise definitions in \cref{sec:flags}.

Conditioning on the colors of the roots in such a proof gives
\begin{equation}\label{eq:weights}
               \alpha-p_T(x)=\sum_j x^{a_j} q_j(x)^2,
\end{equation}
where $a_j\in\mathbb Z_{\ge0}^k$. Indeed, the probability of an assignment of colors to the roots is a monomial, and the conditional mean of a flag is a polynomial in $x$. If $x^*$ is an optimal weighting with all entries positive, each monomial has a formal square root at $x^*$. Thus the Taylor series of the deficit must be a sum of squares. There are two difficulties with the converse. A local representation need not give a polynomial identity, and the colors used in \eqref{eq:weights} are unavailable in an ordinary flag algebra proof.

For increments $u$ with $\sum_i u_i=0$, eliminate $u_k$ and write $\mm=(u_1,\ldots,u_{k-1})$. A sum of squares through degree $L$ means a sum of squares in $\R[u_1,\ldots,u_{k-1}]/\mm^{L+1}$. Thus we discard terms of degree greater than $L$ \emph{after} squaring.

\begin{theorem}\label{thm:isolated}
Let $T$ be a reduced template and $p$ a local statistic. Suppose that the maximum $\alpha$ of $p_T$ on $\Delta_T$ is attained at only finitely many points, all of full support. There is an integer $L$ determined by $p_T$ and $\Delta_T$ for which the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The bound $p\le\alpha$ has a finite flag algebra proof on $\HH(T)$.
\item At every optimal weighting $a$, the formal series $\alpha-p_T(a+u)$ is a sum of squares.
\item At every such $a$, the polynomial $\alpha-p_T(a+u)$ is a sum of squares through degree $L$.
\end{enumerate}
For real algebraic data one can compute $L$ and decide these conditions.
\end{theorem}

Under the hypotheses of \cref{thm:isolated}, Scheiderer's local--global principle~\cite[Corollary 3.17]{sch} makes (ii) equivalent to a polynomial representation of the form \eqref{eq:weights} on the simplex. We use the real Nullstellensatz to bound the number of Taylor coefficients one needs to check and show how to recover an uncolored flag algebra proof from \eqref{eq:weights}. The squares may be chosen independently at different optimal weightings. For algebraic input the test requires no prior bound on the number of vertices in a proof. In \cref{sec:five-parts} we give a family in which the optimal blow-up stays fixed while the existence of a finite proof changes at an explicit threshold.

When the optimal weightings need not be isolated, we ask for one certificate that works at all of them. To state this condition without choosing coordinates, let $\A$ be the real uncolored flag algebra of a hereditary class $\HH$ and $\C$ its cone of finite certificates. A limit records the limiting induced densities along a sequence of growing orders. Let $I$ be the ideal of statistics vanishing at every optimal limit. We say that a certificate $S$ \emph{agrees with $f$ through order $d$} if
\[
                         f-S\in I^{d+1}.
\]
Thus $f-S$ is a finite sum of products of $d+1$ statistics vanishing at every optimum. Along any smooth perturbation through an optimum, $S$ and $f$ then have the same Taylor coefficients through degree $d$, including mixed coefficients.

\begin{theorem}\label{thm:union}
Let $\HH=\bigcup_{T\in\T}\HH(T)$ for a finite nonempty family $\T$ of templates, and let $p$ be any local statistic with limiting maximum $\alpha$ on $\HH$. There is an integer $d$ determined by the templates and the polynomials $p_T$ such that
\[
                f\in\C\quad\Longleftrightarrow\quad f\in\C+I^{2d+1}.
\]
The exponent can be computed for real algebraic data.
\end{theorem}

This allows boundary optima and different representations of the same limit. The bound concerns the order of agreement. The certificate may still use arbitrarily many vertices, so the finite matrix test in \cref{thm:isolated} need not apply.

\subsection{Stability and finite proofs}

Pikhurko, Slia\v can and Tyros~\cite{pst} developed methods for deducing stability from flag algebra calculations. We ask when a stability theorem allows us to extend a flag algebra proof on the extremal templates to the entire forbidden class.

Let $\Forb(\F)$ consist of the $r$-graphs containing no member of a finite family $\F$ as a subgraph. In the rest of the introduction $p$ is the edge density and $\alpha=\pi(\F)\in(0,1)$ is the Tur\'an density. The bound $p\le\alpha$ concerns limiting densities. Write $\lambda(T)=\max_{x\in\Delta_T}p_T(x)$.

Let $\T$ be a finite nonempty list of reduced templates whose blow-ups are $\F$-free, with $\lambda(T)=\alpha$ for each $T\in\T$. Following the terminology of Liu, Mubayi and Reiher~\cite{lmr}, we say that $\F$ is \emph{degree-stable} with respect to $\T$ if there is a $\delta>0$ such that every sufficiently large $n$-vertex $\F$-free $r$-graph $G$ with
\[
                      \delta_1(G)\ge(\alpha-\delta)\binom{n-1}{r-1}
\]
is a spanning subgraph of a blow-up of some $T\in\T$. We omit braces for singleton families.

F\"uredi and Simonovits~\cite[Theorem~2]{fs} and Keevash and Sudakov~\cite[Section~5]{ksf} independently proved degree stability for the Fano plane. Here the template accepts exactly the triples meeting both colors.

Let $\mathcal G$ consist of the subgraphs of blow-ups of the templates in $\T$. Hou, Liu and Zhao~\cite[Theorem~1.1]{hlz} showed that edge stability and vertex-extendability with respect to $\mathcal G$ imply degree stability. For vertex-extendability one only has to verify the conclusion above when $G-v\in\mathcal G$ for some vertex $v$. Chen and Liu~\cite[Theorem~1.7]{chenliu} extended this criterion to a broader class of extremal problems, with applications to generalized Tur\'an problems.

\begin{theorem}\label{thm:transfer}
Suppose that $\F$ is degree-stable with respect to $\T$ as above and that every optimal weighting of each $T\in\T$ has full support. Then $p\le\alpha$ has a finite flag algebra proof on $\Forb(\F)$ if and only if it has one on $\bigcup_{T\in\T}\HH(T)$. In particular the conclusion of \cref{thm:union} holds on $\Forb(\F)$ with the same exponent.
\end{theorem}

For isolated optima we may test the templates separately by \cref{cor:isolated-union}. For $T$ on $[k]$ put $V_T=\{u\in\R^k\colon\sum_i u_i=0\}$, the tangent space of $\Delta_T$.

\begin{corollary}\label{cor:hessian}
Let $r\ge2$ and assume the hypotheses of \cref{thm:transfer}. If the Hessian of $\alpha-p_T$ on $V_T$ is nondegenerate at every optimal weighting of every $T\in\T$, then $p\le\alpha$ has a finite flag algebra proof on $\Forb(\F)$.

For $r=3$ the Hessian condition is automatic. Moreover, each $T\in\T$ then has a unique optimal weighting.
\end{corollary}

Can we replace degree stability by edit stability, even for triple systems with a unique extremal limit? We call $\F$ \emph{edit-stable} with respect to a weighted template if every near-extremal sequence differs, after relabeling, in $o(n^r)$ edges from blow-ups with the prescribed limiting proportions.

Write $b_h(\F)$ for the standard flag algebra bound on $h$ vertices and $\mu_h(\F)$ for the bound obtained by adding all disjoint multiplicativity equations available at that order.

\begin{theorem}\label{thm:negative}
For every $\varepsilon>0$ there is a finite family $\F$ of connected triple systems with $1-\varepsilon<\alpha=\pi(\F)<1$ and a unique optimal limit $W_*$. This limit is a blow-up of a finite simple triple system with positive weights, and $\F$ is edit-stable with respect to it. Every pair of vertices of the template lies in at least two edges. In the flag algebra of $\Forb(\F)$,
\[
             f\in\bigcap_{n\ge1}(\C+I^n)
             \qquad\text{and}\qquad
             b_h(\F)\ge\mu_h(\F)>\alpha\quad\text{for every }h\ge3.
\]
In particular $f\notin\C$. One can require $[\mathbb Q(\alpha):\mathbb Q]\le2$ and take all members of $\F$ of the same order $N$ with minimum degree at least $(1-\varepsilon)\binom{N-1}{2}$.
\end{theorem}

The minimum degree in the last assertion concerns the forbidden triple systems. For the family we construct, \cref{edit} bounds the fraction of triples one needs to change by $C\max\{0,\alpha-p\}^{1/78}+o(1)$, where $C$ may depend on $\F$. In \cref{sec:quantitative} we show that the exponent $1/78$ is best possible.

The family $\F$ is fixed for all $n$ and $h$. The certificates $S_n$ with $f-S_n\in I^n$ must grow with $n$. Indeed, by \cref{prop:order}, for $n>3$ even representing $S_n$ as a local statistic requires at least $n$ vertices.

For graphs, Lov\'asz and Szegedy~\cite{ls} showed that every valid linear inequality in homomorphism densities can be approximated in the coefficient $\ell^1$-norm by sums of squares of labeled quantum graphs. Hatami and Norine~\cite{hn} constructed a positive quantum graph with no such exact representation and proved that the validity of these inequalities is undecidable. In \cref{thm:negative} the inequality is a Tur\'an bound, and the obstruction to a finite proof escapes detection at every fixed Taylor order.

Li and Liu~\cite{univ} encoded a computation in a hypergraph so that the optimality of a prescribed blow-up depends on whether a machine halts. In their construction, whenever the prescribed blow-up is optimal, there are infinitely many extremal limits. We arrange for the proportion $X$ of vertices carrying the computation to vanish at equality. This gives a unique optimal limit and also supplies the factor $X^n$ in the remainder after $n$ steps. We describe the encoding in \cref{sec:encoding}, prove stability in \cref{sec:extremal} and use this remainder to obtain agreement modulo $I^n$ in \cref{sec:uncolored}.

\section{Finite flag algebra proofs and Taylor expansions}\label{sec:flags}

In this section we consider general extremal problems for graphs and hypergraphs. Fix $r\ge2$ and let $\HH$ be any hereditary class of finite simple $r$-graphs with arbitrarily large members. The objective $p$ may be any finite real linear combination of induced densities. In \cref{sec:degree} we specialize to Tur\'an problems.

\subsection{Finite certificates and the order of agreement}

We recall the sampling conventions for flag algebras~\cite{raz}.
Write $\HH_m$ for the set of isomorphism types of $m$-vertex members of $\HH$. An order-$m$ statistic is a real function on $\HH_m$. We extend it to larger orders by averaging over uniform $m$-subsets. Thus the indicator $\ind_H$ of $H\in\HH_m$ extends to the induced density of $H$. Equality means equality after extension to a common finite order. The product uses disjoint uniform samples and ignores all cross-edges. Associativity follows by sampling all the required sets at once. The resulting real algebra is $\A=\A(\HH)$. Its elements are the finite real linear combinations of induced densities.

An ordered root type is a labeled induced subgraph. A flag function $u$ reads this root and a set of $s$ further vertices, and is zero on other root types. Define
\begin{equation*}
  [u^2](H)=\E_{R,B,B'} u(H[R,B])u(H[R,B']),
\end{equation*}
where $R$ is a uniformly sampled ordered tuple of distinct vertices, and $B,B'$ are disjoint uniform $s$-sets outside $R$. More generally $[v]$ averages a rooted expression over its roots, with all products inside the brackets using disjoint extensions of the same roots. We may give the free positions an order by averaging over their permutations. This convention will be convenient when different positions have different tasks.

A certificate for $f$ is a finite identity
\begin{equation}
             f=\sum_i [u_i^2]+\sum_{H\in\HH_m} c_H\ind_H,\qquad c_H\ge0,       \label{eq:cert}
\end{equation}
at a common order $m$. We denote the cone of all such $f$ by $\C=\C(\HH)$. Empty roots give ordinary squares. Fully rooted indicators, summed over root orders, give the nonnegative atoms.

To multiply two rooted squares, concatenate their roots and split a free set uniformly into the prescribed sizes. Use the average of the product of the two flag functions on this split, ignoring edges between the two samples. In the two copies of the new square the splits are independent. Sum over the possible joint root types. This gives the disjoint product exactly. Thus $\C$ contains all squares and is closed under addition and multiplication, i.e., it is a preordering.

Let $K$ be the compact space of limiting induced density vectors of growing sequences in $\HH$. A diagonal subsequence proves sequential compactness, and a diagonal choice realizes any limit of such vectors. Evaluations of $\A$ on $K$ are continuous and multiplicative by the vanishing collision probability. Rooted squares have nonnegative limits by conditioning on the ordered roots in a finite host and comparing independent and disjoint extensions, with error $O(1/|V(H)|)$.

\begin{lemma}[Strict positivity]\label{lem:positive}
If $a\in\A$ is strictly positive on $K$, then $a$ has positive coefficients at some finite order.
\end{lemma}
\begin{proof}
Otherwise we can find arbitrarily large hosts $H$ with $a(H)\le0$. A subsequence of their density vectors converges to a point of $K$ at which $a$ is nonpositive.
\end{proof}

For $h$ at least the order of $p$, let $b_h$ be the maximum of $\lambda(p)$ over probability measures on $\HH_h$ satisfying $\lambda([u^2])\ge0$ for all squares using at most $h$ vertices. A square uses the roots once and the free vertices twice. In a basis of flag indicators each condition for a fixed type and extension size is a positive semidefinite matrix constraint. Raymond, Singh and Thomas~\cite{rst} recovered the polynomial analogues of flag squares by exploiting the symmetry of the underlying semidefinite program.

For $\mu_h$ impose also $\lambda(ab)=\lambda(a)\lambda(b)$ for all products of unrooted statistics of total input order at most $h$. Here we use given representatives, averaging up to order $h$ before applying $\lambda$. By bilinearity it suffices to use indicators. These extra constraints are generally nonlinear. For $\alpha=\max_K p$ we have
\[
                         \alpha\le\mu_h\le b_h.
\]
In either problem, restricting a feasible law at order $h+1$ to a uniform $h$-set gives a feasible law at order $h$ with the same objective value. Thus both bounds are nonincreasing. They converge to $\alpha$ since $b_h\le\max_{H\in\HH_h}p(H)$ and every subsequential limit of maximizing graphs is in $K$. A certificate for $\alpha-p$ implies $b_h=\alpha$ at all sufficiently large orders.

For the edge density, real quantifier elimination~\cite{qe} shows that $b_h$ and $\mu_h$ are algebraic, since both optimization problems have rational data. Thus neither bound can be sharp for the triple system with transcendental Tur\'an density constructed by Li, Liu and Liu~\cite[Theorem~1.1]{lll}. In \cref{thm:negative} both bounds are strict even though $[\mathbb Q(\alpha):\mathbb Q]\le2$.

Let $\C_h\subseteq\R^{\HH_h}$ be the cone given by \eqref{eq:cert} at order $h$, extending each square to this order by averaging. Every feasible law for $b_h$ is nonnegative on $\C_h$, so $B-p\in\C_h$ implies $B\ge b_h$. We give two cases in which equality is attained. We say that $\HH$ is \emph{closed under blow-ups} if it contains all independent blow-ups of its members, with no edge using a class twice.

\begin{lemma}\label{lem:closed}
Suppose that $\HH$ is closed under blow-ups or is a finite union of classes $\HH(T)$. For every $h$ at least the order of $p$, the cone $\C_h$ is closed and $b_h-p\in\C_h$. In particular, $b_h=\alpha$ if and only if $\alpha-p\in\C_h$.
\end{lemma}
\begin{proof}
Take as templates the members of $\HH_h$ in the first case and the given list in the second. Every $H\in\HH_h$ is a blow-up of a listed template, using each color once in the first case. For a template $T$ on $k$ colors and $x\in\Delta_T$, let $\lambda_{T,x}$ be the law obtained by coloring $h$ vertices independently with distribution $x$. For any function $b$ on $\HH_h$,
\begin{equation}\label{eq:sample-coeff}
 \lambda_{T,x}(b)=\sum_{\nu_1+\cdots+\nu_k=h}
        \binom{h}{\nu_1,\ldots,\nu_k}b(T(\nu))x^\nu,
\end{equation}
where $T(\nu)$ has class sizes $\nu_1,\ldots,\nu_k$. If all these expectations vanish, homogeneity forces every coefficient to vanish for each $T$. Thus the laws $\lambda_{T,x}$ span the dual of $\R^{\HH_h}$.

Choose a basis from these laws and let $\lambda_0$ be their average. Then $\lambda_0$ is positive on every atom. Each law is nonnegative on every flag square, since the two extensions are independent given the root colors. Fix a root type and an extension size. If $\lambda_0([u^2])=0$, then each basis law vanishes on $[u^2]$ and hence, by Cauchy--Schwarz, on $[uv]$ for every $v$ in the same block. Thus $[uv]=0$ as a function on $\HH_h$.

We may therefore restrict each block to a complement of the kernel of the quadratic form $u\mapsto\lambda_0([u^2])$. There the flag functions with $\lambda_0([u^2])=1$ form a compact set. The section of $\C_h$ given by $\lambda_0=1$ is the convex hull of their squares over all blocks and the normalized atoms. It is compact since there are finitely many blocks and the ambient space is finite dimensional. Every nonzero element of $\C_h$ is a positive multiple of a point in this section, with multiplier its value under $\lambda_0$. Hence $\C_h$ is closed.

If $b_h-p\notin\C_h$, separation gives a linear functional $\lambda$ nonnegative on $\C_h$ with $\lambda(b_h-p)<0$. Since the atom indicators form a basis and belong to $\C_h$, we have $\lambda(1)>0$. Dividing by $\lambda(1)$ gives a feasible law of value greater than $b_h$, a contradiction.
\end{proof}

Put $\Z=\{W\in K\colon f(W)=0\}$ and $I=\{g\in\A\colon g|_{\Z}=0\}$. Recall that agreement through order $d$ means $f-S\in I^{d+1}$. Diao, Guillot, Khare and Rajaratnam~\cite{dgkr} studied Taylor expansions about the zero graphon using homomorphism densities as monomials. Here we take powers of $I$ before passing to limits. Two statistics can agree on every limit and still differ modulo $I^2$.

For example, let $\HH=\Forb(P_3)$, where $P_3$ is the path with two edges. Every member of $\HH$ consists of a matching and isolated vertices. Thus all growing sequences in $\HH$ converge to the empty graph limit. The edge density $p$ vanishes on this limit, but $p\notin I^2$. Indeed, every element of $I$ has coefficient zero on the empty graph at any order at which it is represented. On a graph with just one edge, at least one of two disjoint samples contains no edge. Consequently, at any sufficiently large common order $m$, a finite sum of products of two elements of $I$ has coefficient zero on the graph with one edge, whereas $p$ has coefficient $1/\binom{m}{2}$.

The condition $f\in\C+I^n$ allows the size of the certificate to depend on $n$. To see why this matters, write $\A_{\le h}$ for the subspace of statistics representable on at most $h$ vertices. We call an $r$-graph connected if the graph joining vertices that occur together in an edge is connected.

\begin{proposition}\label{prop:order}
If $\HH=\Forb(\F)$ and every member of $\F$ is connected, then
\[
                       \A_{\le h}\cap I^{h+1}=\{0\}.
\]
\end{proposition}
\begin{proof}
Fix $W\in\Z$. In a sample from a host retain each position independently with probability $z$. Keep the graph on the retained positions, use the law of $W$ on the remaining positions, and put no edges between the two sets. Connectedness ensures that the result is allowed. Averaging a statistic in this experiment defines a homomorphism $T_z\colon\A\to\A[z]$. Indeed, consistency under restriction gives well-definedness, and the replacements on two disjoint sets have independent internal graphs by multiplicativity of $W$. A statistic on $h$ vertices gives a polynomial of degree at most $h$ by conditioning on the retained set. Since $T_0(g)=g(W)1$, the polynomial $T_z(g)$ is divisible by $z^{h+1}$ for $g\in I^{h+1}$. It must vanish if $g\in\A_{\le h}$. Now set $z=1$.
\end{proof}

Since every statistic has finite order, we obtain for the family in \cref{thm:negative}
\[
         \bigcap_{n\ge1} I^n=\{0\}
         \qquad\text{but}\qquad
         \bigcap_{n\ge1}(\C+I^n)\supsetneq\C.
\]
The $I$-adic topology is therefore Hausdorff, and $\C$ is not closed in it. If $n>3$ and $f-S\in I^n$ for $S\in\C$, a representation of $S$ on fewer than $n$ vertices would put $f-S$ in $\A_{\le n-1}\cap I^n$, giving an exact proof.

\subsection{Absorbing the error}\label{sec:absorb}

By \cref{lem:positive}, strict positivity on all limits implies membership in $\C$. We give a sufficient condition when there are zeros. We state it for a general algebra so that it applies also to the polynomial rings in \cref{sec:templates}. Let $A$ be a commutative unital real algebra with a compact set $K$ of real evaluations on which every element is continuous. Let $P$ be a preordering nonnegative on $K$ and containing every strictly positive element. For $f\ge0$ on $K$ let $I$ be the ideal of elements vanishing on its zero set $Z$ in $K$.

We use a positive coefficient argument of Schweighofer~\cite{sw} (see also Burgdorf, Scheiderer and Schweighofer~\cite[Theorem 6.4]{bss}). Suppose $f=\sum_i b_i t_i$ with $t_i\in P$ and $b_i>0$ on $Z$. Put $S=\sum_i t_i$. By compactness, $f+\epsilon b_i>0$ on $K$ for all $i$ and all sufficiently small $\epsilon>0$. Choose a polynomial $q$ approximating $1/(s+\epsilon)$ uniformly on $[0,\max_K S]$. Then
\[
              b_i+q(S)(f-Sb_i)
\]
is as close as we please to $(f+\epsilon b_i)/(S+\epsilon)$, so we may take all these coefficients strictly positive on $K$. They still give $f$ when multiplied by the $t_i$ and summed. Hence $f\in P$.

Suppose now that a certificate agrees with $f$ to high order. To obtain an exact certificate we need to absorb products of elements of $I$. By polarization it will suffice to control even powers of individual elements.

\begin{lemma}\label{lem:absorb}
Suppose that for some positive integer $d$,
\begin{equation}\label{eq:power}
                       -q^{2d}\in P+fA\qquad(q\in I).
\end{equation}
Then $f\in P$ if and only if $f\in P+I^{2d+1}$.
\end{lemma}
\begin{proof}
By polarization, products of $2d$ elements of $I$ are linear combinations of $2d$th powers of elements of $I$. Thus if $f\in P+I^{2d+1}$ we can write
\[
              f=s+\sum_i e_i q_i^{2d},\qquad s\in P,\quad e_i,q_i\in I .
\]
By \eqref{eq:power} write $q_i^{2d}+s_i=a_i f$ with $s_i\in P$. Choose $c>0$ large enough that $b=c-\sum_i a_i$ is positive on $Z$. Then
\[
                    cf=b s+\sum_i\big((1+b e_i)q_i^{2d}+s_i\big).
\]
All coefficients on the right are positive on $Z$, so the preceding argument applies. The converse is immediate.
\end{proof}

\section{Taylor criteria for blow-ups}\label{sec:templates}

To turn a polynomial identity such as \eqref{eq:weights} into a flag algebra proof, we need a way to distinguish the classes of a blow-up. An appropriate choice of roots will do this, at the cost of a factor that vanishes when a class disappears. This leads to an induction on the number of colors. We prove \cref{thm:union} first and then use it to remove the extra factor in the proof of \cref{thm:isolated}.

\subsection{Polynomials on the simplex}

Write $\Delta_k$ for $\Delta_T$ when $T$ has $k$ colors and put
\[
 B_k\coloneqq\R[x_1,\ldots,x_k]/(x_1+\cdots+x_k-1),\qquad
 P_k\coloneqq\left\{\sum_{\epsilon\in\{0,1\}^k}x^\epsilon
                   \sum_j b_{\epsilon,j}^2\colon b_{\epsilon,j}\in B_k\right\}.
\]
We identify $B_k$ with the polynomial ring in the first $k-1$ variables. The preordering $P_k$ contains every polynomial strictly positive on $\Delta_k$. This follows by homogenization from P\'olya's theorem (see Powers and Reznick~\cite{pr} for a quantitative version). For a direct proof, express the polynomial as the expectation of a function of a fixed number of independent draws from $x$. For each sequence of $m$ colors, average the function over ordered samples of distinct positions. Uniformly in the sequence, this average differs from the value of the polynomial at the empirical distribution by $O(1/m)$. Thus for $m$ large all these averages are positive. Taking the $m$ colors independently with law $x$ gives the original polynomial as a positive combination of monomials.

\begin{lemma}\label{lem:mass-power}
Let $g\in B_k$ and let $J$ be the ideal of polynomials vanishing on $Z\coloneqq\{x\in\Delta_k\colon g(x)=0\}$. There is a positive integer $d$ such that
\[
                  -q^{2d}\in P_k+gB_k\qquad\text{for every }q\in J.
\]
For real algebraic coefficients of $g$ one can compute such a $d$.
\end{lemma}

\begin{proof}
Recall that the support $\operatorname{supp} P\coloneqq P\cap(-P)$ of a preordering $P$ is an ideal. Indeed, every ring element is a difference of two squares, since $4a=(a+1)^2-(a-1)^2$.

Choose generators $g_1,\ldots,g_s$ of $J$ by the Hilbert basis theorem. For each $i$ there is a positive integer $N_i$ such that
\begin{equation}\label{eq:mass-ns}
                 g_i^{2N_i}+\sigma_i=A_i g,\qquad \sigma_i\in P_k,\quad A_i\in B_k.
\end{equation}
To see this, introduce variables $y_j$ with $y_j^2=x_j$ for $j\in[k]$. Every real solution of these equations and $g=0$ projects to a point in $Z$. By the real Nullstellensatz~\cite[Chapter II, Theorem 3.4]{fg}, modulo the equations $y_j^2=x_j$ we have $g_i^{2N_i}+\sum_\ell h_\ell(x,y)^2=A(x,y)g$. Reduce the $y$-monomials to squarefree ones and average over all sign changes of $y$. Only products of equal $y$-monomials survive, giving \eqref{eq:mass-ns}.

Thus $g_i^{2N_i}\in\operatorname{supp}(P_k+gB_k)$ for every $i$. Choose a positive integer $d$ with $2d>\sum_i(2N_i-1)$. Every product of $2d$ generators is divisible by some $g_i^{2N_i}$, so $J^{2d}\subseteq\operatorname{supp}(P_k+gB_k)$.

For completeness, generators of $J$ for algebraic input can be found as follows. Split $Z$ according to the coordinates that vanish, leaving equations and strict inequalities on each piece. Decompose the complex variety of the equations into irreducible components.

On a component invariant under conjugation, use real quantifier elimination~\cite{qe} to test for a nonsingular real point satisfying the strict inequalities. If one exists, the corresponding real patch is Zariski dense in the component. Indeed, in local coordinates a polynomial vanishing on this patch vanishes on a real open set and hence on a complex neighborhood. We retain this component. Otherwise all relevant points lie in its singular locus. For a component distinct from its conjugate they lie in the intersection of the two. In either case continue on a variety of smaller dimension.

These operations and the intersection of the ideals of the retained components use polynomial factorization and elimination over algebraic numbers. Taking real and imaginary parts of the generators gives generators over $\R$. For $Z=\varnothing$ take $J=B_k$.

For each generator search for \eqref{eq:mass-ns} by increasing a common bound on $N_i$ and the degrees of $A_i$ and the polynomials squared in $\sigma_i$. At each stage a Gram matrix bounds the number of squares, so real quantifier elimination decides the test.
\end{proof}

\subsection{Recovering the colors}

Let $\T$ be a nonempty finite list of templates and $\HH=\bigcup_{T\in\T}\HH(T)$. We merge colors with identical rows and discard isomorphic repetitions. For $T$ on $k$ colors write $B_T=B_k$ and $P_T=P_k$. If $q\in\A(\HH)$, let $q_T(x)$ be its value when we sample the colors independently with law $x$ and use the edge rule of $T$. These evaluations account for all limits in $\HH$. Indeed, along a subsequence we may fix the template and let the class proportions converge. Conversely we can approximate any proportions by integer class sizes.

In fact the map $q\mapsto(q_T)_{T\in\T}$ is injective. If all the $q_T$ vanish, apply \eqref{eq:sample-coeff} at any order representing $q$. The coefficients give $q(T(\nu))=0$ on every blow-up at that order. Thus equality on all limits gives equality of finite coefficients here.

Conditioning on the colors of the roots of a flag square gives a sum of monomial weights times squares of polynomials in $x$. The evaluation of an indicator is a sum of monomials with nonnegative coefficients. Consequently $q_T\in P_T$ whenever $q\in\C(\HH)$.

Call $T$ \emph{maximal} in the list if its table cannot be obtained by restricting another listed template to a subset of its colors. We show how to recover the colors of any maximal $T$ up to an automorphism. Let $k$ be its size and $K$ the largest size in the current list. Take an ordered root with $h_T=r(K-k+1)$ positions in each displayed color and require the induced blow-up of $T$ on these positions.

Suppose the root occurs in a blow-up of $U$ in the list. Two vertices in different displayed classes are distinguished by some $r-1$ other positions, since the corresponding rows of $T$ differ and $h_T\ge r$. Thus the sets of actual colors used by the displayed classes are disjoint. Each uses at most $K-k+1$ colors, so we may choose one occurring at least $r$ times in each class. These choices reproduce every entry of $T$, including tuples with repetitions. Maximality gives $U=T$ up to isomorphism. Hence each class uses just one color and all assignments differ by automorphisms. Testing a further vertex against the root determines its relative color.

Let $\Gamma=\Aut(T)$ and let $\mathcal R_T$ denote averaging over $\Gamma$. The root event has probability $|\Gamma|D_T$, where $D_T\coloneqq(x_1\cdots x_k)^{h_T}$. Given the root we can realize a monomial in the relative color probabilities by prescribing the colors of further positions. Taking linear combinations, averaging over the roots and dividing by $|\Gamma|$ realizes $D_T\mathcal R_T(u)$ for every $u\in B_T$. To obtain $D_T\mathcal R_T(x^\epsilon u^2)$, add one root in each relative color $i$ with $\epsilon_i=1$ and use two disjoint samples for the polynomial $u$. Both constructions vanish on every other template. Thus, identifying a polynomial on $T$ with its extension by zero to the other templates, we have
\begin{equation}\label{eq:template-lift}
        D_T\mathcal R_T(B_T)\subseteq\A(\HH),\qquad
        D_T\mathcal R_T(P_T)\subseteq\C(\HH).
\end{equation}

\begin{proof}[Proof of \cref{thm:union}]
The factor $D_T$ vanishes precisely when some color is missing. We therefore first find a certificate on the smaller class obtained by omitting at least one color from each largest template.

More precisely, we prove by induction on the largest size $k$ that, for a common positive integer $d$,
\begin{equation}\label{eq:template-power}
      -q^{2d}\in\C(\HH)+f\A(\HH)
      \qquad\text{whenever $q$ vanishes on the zeros of $f$ in $\HH$}.
\end{equation}
Here zeros are taken among limits. Throughout the induction we keep the original $f$, even if its restriction has no zeros. For $k=1$ the algebra consists of all functions on a subset of the complete and empty limits, distinguished by the edge indicator. We may take $d=1$ since $q^2/f$, extended by zero at zeros of $f$, belongs to this algebra.

Assume $k\ge2$. Retain all templates of smaller size and replace each template of size $k$ by its restrictions to nonempty proper subsets of the colors. Reduce the resulting list as before and denote its class by $\HH'$. Let $e$ be the exponent in \eqref{eq:template-power} for $\HH'$. Every statistic and every certificate on $\HH'$ extends to one on $\HH$ by extending the relevant functions on types or flags by zero. Thus for a given $q$ as in \eqref{eq:template-power} the induction hypothesis gives $s\in\C(\HH)$ and $a\in\A(\HH)$ such that
\[
                          H\coloneqq q^{2e}+s-af
\]
vanishes on $\HH'$. For each removed template $T$, the polynomial $H_T$ vanishes on every facet of $\Delta_k$, hence is divisible by every $x_i$ in $B_k$. These linear factors are pairwise relatively prime, so $H_T=(x_1\cdots x_k)v_T$ for some $v_T\in B_k$.

For each removed template $T$, choose $b_T$ as in \cref{lem:mass-power} for $f_T$, and put $b=\max_T b_T$. Then $q_T^{2b}$ belongs to the ideal $\operatorname{supp}(P_T+f_T B_T)$. In particular,
\[
                  -v_T^r q_T^{2b}=\sigma_T+f_T A_T,\qquad
                  \sigma_T\in P_T,\quad A_T\in B_T.
\]
Since $T$ has maximum size, $h_T=r$. Multiplying by $D_T=(x_1\cdots x_k)^r$ gives $-H_T^r q_T^{2b}$ on the left. Average over $\Aut(T)$ and apply \eqref{eq:template-lift} to the two terms on the right. Summing over the removed templates gives
\[
                       -H^r q^{2b}\in\C(\HH)+f\A(\HH),
\]
since $H$ and the lifted terms vanish on every smaller template. Finally, modulo $f\A(\HH)$,
\[
             (H^r-q^{2er})q^{2b}
                \equiv\big((q^{2e}+s)^r-q^{2er}\big)q^{2b}.
\]
The right-hand side belongs to $\C(\HH)$ by expansion. Adding the last two relations proves \eqref{eq:template-power} with $d=re+b$.

The recursion uses only restrictions of the templates and \cref{lem:mass-power}. For algebraic data the optimum on each simplex is computable by real quantifier elimination. Applying \cref{lem:absorb} now gives the asserted exponent $2d+1$.
\end{proof}

\subsection{Isolated optimal weightings}

We give a direct proof of the finite test. The first step, from truncated series to $P_k$, also proves the special case of the local--global principle mentioned in the introduction (see also \cite[Theorem 2]{ckm}). The second step removes the factor $D_T$ in \eqref{eq:template-lift}.

\begin{proof}[Proof of \cref{thm:isolated}]
Let $T$ be the given template on $k$ colors. The result is immediate for $k=1$, so assume $k\ge2$. Put $g=f_T=\alpha-p_T$ and write $Z$ for the set of optimal weightings. If $f$ has a certificate, then $g\in P_k$. At any $a\in Z$ each $x_i$ has positive constant term in its expansion at $a$, so it has a formal square root there. Thus $g$ is formally a sum of squares at $a$, which gives a sum of squares modulo terms of degree greater than $L$ for every $L$.

Conversely, let $J$ be the ideal of polynomials in $B_k$ vanishing on $Z$. Take $d$ from \cref{lem:mass-power} for $g$ and set $L=2d$. By \cref{lem:absorb}, it suffices to show that $g\in P_k+J^{L+1}$. Write $\mm_a$ for the maximal ideal of $a\in Z$. Since these ideals are pairwise comaximal, $J=\prod_{a\in Z}\mm_a$ and the Chinese remainder theorem gives
\[
             B_k/J^{L+1}\simeq\prod_{a\in Z}B_k/\mm_a^{L+1}.
\]
The components of $g$ are precisely its Taylor expansions through degree $L$. If each is a sum of squares, pad the lists with zeros to a common length and lift the corresponding summands simultaneously before squaring. This gives $g\in P_k+J^{L+1}$, as desired. Hence $g\in P_k$.

The root construction in \eqref{eq:template-lift} now gives an uncolored statistic $D$ with evaluation $D_T$ and $Df\in\C$, since $g$ is invariant under $\Aut(T)$. To remove $D$, let $m$ be the exponent of $I$ in \cref{thm:union} for the single template $T$. The set
\[
                     S\coloneqq\{D_T(a)\colon a\in Z\}
\]
is finite and consists of positive numbers. Choose a polynomial $Q$ agreeing with $z^{-1/2}$ through degree $m-1$ at every $z\in S$, again by the Chinese remainder theorem. Then $1-zQ(z)^2$ is divisible by $(\prod_{s\in S}(z-s))^m$. Since $\prod_{s\in S}(D-s)\in I$, we get
\[
           f=Q(D)^2 Df+\big(1-DQ(D)^2\big)f\in\C+I^m.
\]
Now \cref{thm:union} gives $f\in\C$.

For algebraic input we can determine $\alpha$ and the finite set $Z$ by real quantifier elimination and compute $L$ by \cref{lem:mass-power}. At each $a$ let $v$ list the monomials of degree at most $L$ in $u_1,\ldots,u_{k-1}$ and set $u_k=-\sum_{i<k}u_i$. It suffices to match the coefficients of $g(a+u)$ and $v^\top Q_a v$ through degree $L$, with $Q_a\succeq0$. This finite matrix test uses only the exponent from the simplex calculation.
\end{proof}

\begin{corollary}\label{cor:isolated-union}
The same Taylor test applies to a finite union of blow-up classes of reduced templates if each template attaining $\alpha$ has finitely many optimal weightings, all of full support. It suffices to test these templates separately.
\end{corollary}

\begin{proof}
Necessity follows by restriction. For sufficiency, each $T$ attaining $\alpha$ is maximal in the list, since extending an optimal weighting by zeros on a larger template would give a boundary optimum. The individual tests give $f_T\in P_T$ for these $T$. Sum their root statistics from \eqref{eq:template-lift}, normalized by the respective automorphism group orders, to obtain $D$. Then $Df\in\C$ and $D$ takes only finitely many values on the optimal limits, all positive. The same interpolation as in \cref{thm:isolated} finishes the proof.
\end{proof}

\subsection{A family with a fixed extremal construction}\label{sec:five-parts}

We illustrate \cref{thm:isolated} with a family of graph inequalities. The same complete five-partite graph is extremal throughout the family, and the fourth-degree term decides whether there is a finite proof.

Let $T=K_5$, let $a=(1,2,3,4,5)/15$ and write $e_j$ for the $j$th elementary symmetric polynomial. In a complete five-partite graph with limiting proportions $u$ the density of $K_j$ is $j!e_j(u)$. Put
\[
       (x,y,z,w)\coloneqq \big(t(K_j)-j!e_j(a)\big)_{j=2}^5,
\]
where $t(K_j)$ denotes the clique density. For $\lambda>0$ consider the following variation of the Choi--Lam quartic~\cite{cl}, where the cyclic sum is over $x,y,z$.
\[
    h_\lambda\coloneqq \frac{33}{32}\sum_{\cyc}x^2y^2+w^4-3xyzw
                        +\lambda(x^4+y^4+z^4).
\]
By the arithmetic--geometric mean inequality $\sum_{\cyc}x^2y^2+w^4\ge4|xyzw|$, so $h_\lambda$ is nonnegative and vanishes only at the origin. The four clique densities determine the five proportions up to permutation, since $e_1(u)=1$. Thus $-h_\lambda$ has maximum zero on $\HH(T)$, with a unique optimal limit.

We claim that $h_\lambda\in\C$ precisely when $\lambda\ge1/64$. For sufficiency observe that
\[
 h_{1/64}=\sum_{\cyc}(xy-zw/2)^2+
             \left(w^2-\frac{x^2+y^2+z^2}{8}\right)^2 .
\]
For larger $\lambda$ add a multiple of $x^4+y^4+z^4$. These identities give certificates on twenty vertices even in the class of all graphs.

Conversely, $x,y,z,w$ are local coordinates at $a$. Indeed, the roots of the monic polynomial with roots $a_1,\ldots,a_5$ are simple and hence depend analytically on the coefficients near this point. By \cref{thm:isolated}, a certificate would make $h_\lambda$ a formal sum of squares in these coordinates. Comparing the lowest terms shows that it must be a sum of squares of quadratic forms. In the graph gluing algebra graded by edge count, Blekherman, Raymond, Singh and Thomas~\cite[Corollary~2.5]{brst} likewise showed that the lowest nonzero homogeneous part of a sum of squares is a sum of squares.

Write $h_\lambda=\|Q\|^2$ for a vector of quadratic forms. The cyclic squares above vanish at $(\varepsilon_1,\varepsilon_2,\varepsilon_3,2)$ whenever the three signs have product one. Averaging $Q$ over these four points cancels the mixed terms, giving
\[
  \frac14\sum_{\varepsilon_1\varepsilon_2\varepsilon_3=1}
  Q(\varepsilon_1,\varepsilon_2,\varepsilon_3,2)
  =\sum_{i=1}^3Q(\mathbf e_i)+4Q(\mathbf e_4)
\]
for the standard basis of $\R^4$. By the triangle inequality,
\[
  4\le 3\sqrt\lambda+\sqrt{h_\lambda(1,1,1,2)}
    =3\sqrt\lambda+\sqrt{419/32+3\lambda}.
\]
The right-hand side increases strictly with $\lambda$ and equals $4$ at $\lambda=1/64$.

The same threshold holds on the class of all graphs if we add to $h_\lambda$ the induced density of a single edge and an isolated vertex, and the density of $K_6$. Both terms are nonnegative atoms vanishing on $\HH(T)$. Restriction and \cref{lem:closed} show that below the threshold every finite flag bound on the negative of this statistic is strictly positive.

Every extremizing sequence is still close in edit distance to the same five-partite construction. The complement has $\delta n^3$ induced three-vertex paths, where $\delta=o(1)$. If $\delta=0$ it is already a disjoint union of cliques. Otherwise, while the remaining graph has at least $\varepsilon n^2$ edges, let $t(v)$ count its induced three-vertex paths containing $v$. Since $\sum_v t(v)\le3\delta n^3$ and $\sum_v|N[v]|\ge2\varepsilon n^2$, some $v$ satisfies
\[
                  t(v)\le \frac{3\delta n}{2\varepsilon}|N[v]|.
\]
Making $N[v]$ a clique and separating it from the rest costs exactly $t(v)$ edits, one per path with $v$ as midpoint or endpoint. Set this clique aside and repeat. The cliques are disjoint, so including deletion of the remaining edges we use at most $(\varepsilon+3\delta/(2\varepsilon))n^2$ edits. Taking $\varepsilon=\sqrt\delta$ gives a complete multipartite graph in the original problem within $O(\sqrt\delta)n^2$ edits.

If the mass outside the five largest parts is $\eta$, six independent vertices lie in distinct parts with probability at least $\eta^5$. Thus the vanishing $K_6$ density forces $\eta=o(1)$. After absorbing these vertices into the five parts, their proportions tend to $a$ up to permutation, by the clique densities.

Write $f_\lambda$ for $h_\lambda$ with the two densities added, and let $I$ be the ideal of statistics vanishing at the common optimal limit. For $0<\lambda<1/64$ we have
\[
       f_\lambda-f_{1/64}=(\lambda-1/64)(x^4+y^4+z^4)\in I^4.
\]
Thus the finite proof for $f_{1/64}$ agrees with $f_\lambda$ through degree three. Agreement through degree four is impossible, since restriction to $\HH(T)$ would express $h_\lambda$ as a sum of squares of quadratic forms. In \cref{thm:negative} the obstruction persists even though we can match every prescribed degree.

\section{Degree stability and finite proofs}\label{sec:degree}

Let $\HH=\Forb(\F)$ and $\HH_0=\bigcup_{T\in\T}\HH(T)$ be as in \cref{thm:transfer}. Restriction to $\HH_0$ is immediate. For the converse we use a certificate on $\HH_0$ twice. Extending its flags to $\HH$ leaves an error on samples outside $\HH_0$. Applying it to a blow-up reconstructed from the graph gives a gain on these samples.

The proof works for any hereditary class $\HH$ containing $\HH_0$ with limiting maximum $\alpha$ and satisfying the minimum degree hypothesis of \cref{thm:transfer}. Deleting vertices keeps us in $\HH$, and the minimum degree hypothesis places the remaining graph in a blow-up. We will use this observation in \cref{d3:sec:lift}.

Here and in \cref{sec:uncolored} we pass from an estimate near equality to a coefficient identity as follows. Suppose $B$ indicates a fixed sample event, $|E|\le CB$ coefficientwise, and $E(G)\ge2cB(G)$ on all sufficiently large allowed $G$ with $p(G)>\alpha-\eta$, where $c,\eta>0$. For each integer $s\ge1$ there is an $M>0$ with
\begin{equation}\label{eq:extend-gain}
                         E-cB+MBf^{2s}\in\C .
\end{equation}
Indeed, exposing the sample for $B$ first gives $(Bf^{2s})(G)=B(G)((\alpha-p(G))^{2s}+O(1/|V(G)|))$. The collision bound for $2s$ independent edges of the complete $r$-graph is uniform in the exposed sample. Taking $M\eta^{2s}>C+c$ gives nonnegative coefficients at a sufficiently large order, even when $B(G)$ is very small.

Here and in \cref{d3:sec:limit}, fix $0<\theta<\alpha$ and repeatedly delete vertices of current normalized degree below $\alpha-\theta$. Let $\beta$ be the fraction deleted from a $v$-vertex graph $G$ and $p_c$ the density of the remaining \emph{core}. Stop if fewer than $r$ vertices remain and then set $p_c=0$. Counting each lost edge at its first deleted vertex gives
\begin{equation}\label{eq:pruned}
   \alpha-p(G)\ge\theta(1-s)+s(\alpha-p_c),\qquad
   s=\binom{(1-\beta)v}{r}\bigg/\binom vr.
\end{equation}
If $p(G)>\alpha-\theta/2$, then $p_c\le1$ gives $s>\theta/(2(1-\alpha+\theta))$. Thus the core has linear size and $p_c\ge p(G)$.

Consider a sequence with $\beta=o(1)$. A test on a fixed number of roots succeeds with probability $\rho+o(1)$. On success we predict whether a fresh $r$-set is an edge. When at most one root was deleted, assume the following.
\begin{itemize}
\item On the core the prediction is independent of the roots. Its mean minus the actual density is $g$, and the fraction of disagreements is $O(\Delta)$, where $\beta\le\Delta=o(1)$.
\item For each deleted vertex the predicted normalized degree into the core outside the roots is at least $\alpha-\theta/4$.
\end{itemize}
Counting a gain of zero on failure, we have
\begin{equation}\label{eq:pruned-gain}
       \E\big[\ind_{\rm success}(\ind_{\rm predicted\ edge}-\ind_{\rm actual\ edge})\big]
                \ge \rho(g+r\theta\beta/2)-o(\Delta).
\end{equation}
Two deleted positions among the roots and query cost $O(\beta^2)$. For a query in the core expose it first. Avoiding it changes the success probability by $O(1/|V(G)|)$ uniformly, costing only $O(\Delta/|V(G)|)$ on disagreements. For one deleted query vertex expose it and the roots first. The actual degree into the remaining core is at most $\alpha-\theta+o(1)$, since only an $O(\beta+1/|V(G)|)$ fraction of extensions at deletion have been excluded. Such queries with success have probability $(\rho+o(1))r\beta$. This proves \eqref{eq:pruned-gain}. Throughout, $o(\Delta)$ denotes a term bounded in absolute value by $\varepsilon_G\Delta$ with $\varepsilon_G\to0$, even when $\Delta=0$.

In both applications we must replace true core labels by labels read from the roots. Each reading uses only the roots and that vertex. An error means that the test succeeds and a core vertex receives a wrong label. Suppose each query position has error probability at most $e$, and two errors, or one error and a deleted query vertex, occur with probability $O(\Delta^2)$.

Fix the roots and a misclassified vertex. Change its label alone and average over $r-1$ further vertices drawn uniformly from the remaining core with their true labels. If this \emph{mean change} lies in $[-\xi,\xi]$ uniformly, replacing all core labels changes the expected gain by at most
\begin{equation}\label{eq:label-change}
                              r\xi e+O(\Delta^2).
\end{equation}
Indeed, outside the exceptional queries just counted, the change equals the sum of the individual changes on core queries and is zero otherwise. In each summand expose only the roots and the specified vertex first. We never condition on the other labels being read correctly.
\begin{proof}[Proof of \cref{thm:transfer}]
Suppose we have a certificate on $\HH_0$. Write $\C=\C(\HH)$, and discard isomorphic repetitions from $\T$. A map $\phi$ between the colors of two listed templates $T,U$ that preserves all accepted tuples must be an isomorphism. Indeed, for any maximizing vector $a$ of $T$ we have
\[
                \alpha=p_T(a)\le p_U(\phi_*a)\le\alpha.
\]
Full support of the maximizing vectors of $U$ forces $\phi$ to be onto. Positivity of every $a_i$ forces $\phi$ to preserve nonedges too, and distinct rows of $T$ give injectivity.

Put $k=\max_{T\in\T}|V(T)|$ and choose $\ell\ge\max\{k+1,3\}$. For each $T$ we use an ordered sample $A$ consisting of $\ell$ blocks, each with $r$ positions for each color of $T$. Require all the edges prescribed by the displayed colors across the whole sample, ignoring nonedges. Write $R_{T,A}$ for this event. For a vertex $v$ outside $A$, each block reads its incidences with all $(r-1)$-tuples of colors, using slot $j$ of color $i_j$ in position $j$ for the tuple $(i_1,\ldots,i_{r-1})$. It votes for the row of $T$ it sees. Take a strict majority, with arbitrary fixed defaults for a failed row test or a failed majority. This assigns a color to $v$ using only $A$ and $v$.

Suppose that the test succeeds and all but at most one block lie together in a subgraph of a blow-up of $U\in\T$. Each displayed color has at least $rk$ representatives in these blocks. Choose an actual color occurring at least $r$ times among them. The chosen colors give a map of the kind considered above, so $U=T$ up to an automorphism. In fact all the representatives in the intact blocks have the prescribed colors up to this automorphism. After undoing the permutation, the true row of a representative of displayed color $i$ contains row $i$, by testing against the chosen representatives and avoiding the vertex itself. At a maximizing vector of $T$ every row has conditional edge probability $\alpha$, by stationarity and homogeneity. Thus containment implies equality.

Let $s_i(A)$ be the rooted probability of assigning color $i$ to a fresh vertex. The predicted edge density on a fresh $r$-tuple is $p_T(s(A))$ as a coefficient identity, since the coloring of each position uses only that position and the common roots. Set
\[
 R\coloneqq\sum_{T\in\T}[R_{T,A}],\qquad
 L\coloneqq\sum_{T\in\T}[R_{T,A}(p_T(s(A))-p)].
\]
The sums simply add the contributions of the different tests. In particular the root sizes need not be the same. By \eqref{eq:weights},
\[
               Rf-L=\sum_{T\in\T}[R_{T,A}(\alpha-p_T(s(A)))]\in\C.
\]
Indeed $\sum_i s_i(A)=1$, and a monomial in the $s_i(A)$ can be inserted as a weight by exposing more roots. On an exact blow-up any successful test predicts all edges and nonedges correctly, so $L$ vanishes coefficientwise on $\HH_0$.

Lift the proof on $\HH_0$ to $S\in\C$ by extending the flag functions and atom coefficients by zero on extra types. Fix any $h$ large enough that $L$ and $f-S$ both vanish on every member of $\HH_0$ of order $h$. Let $b$ indicate failure to belong to $\HH_0$ at this order. For a sufficiently large constant $C$,
\begin{equation}\label{atom}
              f+Cb\in\C,\qquad |L|\le Cb
                  \quad\text{coefficientwise in the second inequality}.
\end{equation}
Indeed $f-S+Cb$ has nonnegative coefficients.

We claim that there exist $c,\eta>0$ such that on all sufficiently large allowed hosts
\begin{equation}\label{near}
             p(G)>\alpha-\eta\quad\Longrightarrow\quad L(G)\ge 2c b(G).
\end{equation}
Take any sequence of allowed $G$ with $n\to\infty$ and $p(G)\to\alpha$. Form the core with $0<\theta<\min(\delta,\alpha/2)$. Since the core has linear size and is $\F$-free, $p_c\le\alpha+o(1)$. Thus \eqref{eq:pruned} gives $s\to1$ and $\beta=o(1)$.

The core lies in a blow-up by degree stability. Its density tends to $\alpha$, so its proportions approach the maximizing set and the fraction $\mu$ of missing edges among core $r$-sets tends to zero.

Pass to a subsequence with fixed core template and convergent proportions. For that template the test succeeds with limiting probability $\rho$ bounded away from zero uniformly, since the prescribed assignment suffices unless a missing edge occurs on the roots. Here we use compactness and full support. By the map argument all other templates require at least two deleted positions, costing $O(\beta^2)$.

On success with at most one deleted root temporarily use the true core colors aligned with the intact blocks, keeping the assigned colors of deleted vertices. Then $g=\mu$ and $\Delta=\mu+\beta$ in \eqref{eq:pruned-gain}. Every assigned color predicts degree $\alpha+o(1)$ into the core by stationarity.

To apply \eqref{eq:label-change}, disregard tests with two or more deleted roots, of probability $O(\beta^2)$. If a core vertex $v$ receives a wrong color, at least two blocks must witness this error. Each contains a deleted vertex or supplies the other $r-1$ positions of a missing edge through $v$. Dropping the success requirement, a union bound gives probability $O(\beta+\mu)$ for each specified witness. For two wrong labels we can choose distinct witnessing blocks. The two events then use disjoint positions and have joint probability $O(\Delta^2)$, by sampling independently and conditioning on disjointness. The same argument applies to a wrong label and a deleted query vertex.

Thus $e=O(\Delta)$. Since every color has degree $\alpha+o(1)$ even after excluding the roots and $v$, we may take $\xi=o(1)$. Combining \eqref{eq:pruned-gain} and \eqref{eq:label-change} gives
\[
                  L(G)\ge\rho(\mu+r\theta\beta/2)-o(\Delta).
\]
Since $b(G)\le h\beta+\binom hr\mu$ and $\rho$ has a uniform positive lower bound, this gives \eqref{near} for a common $c>0$. Failure of uniform thresholds would give a contradicting sequence.

Applying \eqref{eq:extend-gain} with $s=1$ and adding $Rf-L$ gives $Vf-cb\in\C$, where $V=R+Mbf$ is nonnegative on the compact space of limits. As in \cref{sec:absorb}, approximate $1/(v+\epsilon)$ uniformly on the range of $V$ by a polynomial $q$, with $\epsilon=c/(2C)$. We may require $q(V)$, $a=1-Vq(V)$ and $cq(V)-Ca$ to be strictly positive, since for the reciprocal the last two functions are $\epsilon/(V+\epsilon)$ and $(c/2)/(V+\epsilon)$. By \cref{lem:positive} and \eqref{atom},
\[
             f=a(f+Cb)+q(V)(Vf-cb)+(cq(V)-Ca)b\in\C.
\]

Finally, restriction sends the ideal of optimal limits in $\HH$ into the corresponding ideal in $\HH_0$, since the two maxima agree. Thus agreement through order $2d$ in $\HH$ gives the same agreement in $\HH_0$. Apply \cref{thm:union} there and transfer the resulting certificate back to $\HH$.
\end{proof}

\begin{remark}
The proof also transfers the exponent $d$ in \eqref{eq:template-power}. Suppose $f$ has a finite proof on $\HH_0$. Then for every $q\in I$ there is a constant $C_q>0$ such that
\begin{equation}\label{eq:transfer-power}
                         C_q f-q^{2d}\in\C(\HH).
\end{equation}
Indeed, restrict $q$ to $\HH_0$, apply \eqref{eq:template-power} and extend the certificate and the multiplier to $\HH$. We obtain $S\in\C(\HH)$ and $a\in\A(\HH)$ such that $v=q^{2d}+S-af$ vanishes on $\HH_0$. Choose $h$ in the proof above large enough to witness this vanishing. Then $Vf-cb\in\C(\HH)$, and $Dcb-v$ has nonnegative coefficients for some $D>0$, since $v$ vanishes wherever $b=0$. Hence
\[
             (a+DV)f-q^{2d}=S+D(Vf-cb)+(Dcb-v)\in\C(\HH).
\]
Choose $C_q>0$ larger than the maximum of $a+DV$ on all limits. Now apply \cref{lem:positive} to $C_q-a-DV$ and use $f\in\C(\HH)$. The sample size $h$ may depend on $q$, whereas $d$ is fixed.
\end{remark}

In polynomial optimization, Nie~\cite{nie} proved finite convergence of Lasserre's hierarchy under the Archimedean condition, assuming constraint qualification, strict complementarity and second-order sufficiency at every minimizer. In \cref{cor:hessian} the optimal weightings lie in the relative interior of the simplex, so we can complete the squares directly.

\begin{proof}[Proof of \cref{cor:hessian}]
Fix $T\in\T$ and an optimal weighting $a$. Since $a$ has full support, $g(u)=\alpha-p_T(a+u)$ has a local minimum at the origin of $V_T$. Hence $g(0)=0$, $Dg(0)=0$ and $D^2g(0)$ is positive semidefinite. Under the nondegeneracy assumption it is positive definite, so $a$ is isolated. Thus the compact set of optimal weightings of $T$ consists of isolated points and is finite.

Choose linear coordinates $z$ on $V_T$ in which the quadratic part of $g$ is $\sum_i z_i^2$. Starting with $q_i=z_i$, we complete the squares one degree at a time. For $m\ge3$, write the degree-$m$ part of $g-\sum_i q_i^2$ as $2\sum_i z_i h_i$ by factoring one variable out of each monomial. Replacing $q_i$ by $q_i+h_i$ corrects degree $m$ without affecting lower degrees, since $q_i$ has linear part $z_i$ and $h_i$ is homogeneous of degree $m-1$. This defines formal series $q_i$ with $g=\sum_i q_i^2$. Now \cref{cor:isolated-union} gives a finite proof on $\HH_0$ and \cref{thm:transfer} extends it to $\HH$.

Suppose now that $r=3$. For any nonzero $u\in V_T$, the polynomial
\[
                     t\longmapsto \alpha-p_T(a+tu)
\]
has degree at most three and is nonnegative on the interval where $a+tu\in\Delta_T$. It is positive at both endpoints by the full support assumption. Every interior zero has even multiplicity, so $0$ is its only zero on the interval and has multiplicity two. Thus $D^2g(0)[u,u]>0$ in every nonzero direction, and no other point of $\Delta_T$ is optimal.
\end{proof}

\begin{remark}
On the blow-ups themselves the Hessian can vanish identically at the optimum. For even $r\ge4$, let $T_r$ be the two-color template accepting an $r$-tuple if each color occurs an odd number of times, as in the construction studied by Keevash and Sudakov~\cite{ks}. The binomial theorem gives
\[
      \frac12-p_{T_r}\left(\frac12+t,\frac12-t\right)=2^{r-1}t^r.
\]
The balanced weighting is the unique optimum. The deficit is a square, so \cref{thm:isolated} gives a finite proof on $\HH(T_r)$ even though the first nonzero term has degree $r$.
\end{remark}

\section{Encoding a computation in a triple system}\label{sec:encoding}

The bound in \cref{thm:negative} has a finite proof on the blow-ups of the extremal template $T$. Indeed, every blow-up occurs in a sample from $W_*$ and hence is allowed. Every optimal weighting of $T$ gives $W_*$ by uniqueness. Since each pair of vertices of $T$ belongs to an edge, a copy of $T$ must meet every part. Such a copy has positive density in $W_*$, so every optimum has full support. Now apply the cubic argument in \cref{cor:hessian} and \cref{thm:isolated}. It is the extension to the whole forbidden class that fails.

We adapt the construction of Li and Liu~\cite{univ}. Given a machine and its input, we produce a list of forbidden families and candidate densities. The list lets us choose the parameters in the nonhalting case without having to compute how large they must be.

\begin{proposition}\label{prop:encoding}
Given a deterministic machine with its input, one can effectively enumerate triples $(\F_N,\alpha,m)$, where $0<\alpha<1$ is real algebraic of degree at most two and $\F_N$ is a finite family of connected triple systems of order $N$ with minimum degree at least $(1-4/m)\binom{N-1}2$. The following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If the machine halts, $\pi(\F_N)>\alpha$ for every triple in the enumeration.
\item If the machine does not halt, the enumeration contains a sequence of triples with $m\to\infty$ and $\alpha\to1$ for which $\pi(\F_N)=\alpha$. For each of these choices there is a unique optimal limit, given by a blow-up of a finite simple triple system with positive weights, and the family is edit-stable. Every pair of vertices of this template lies in at least two edges. Moreover,
\[
                   \alpha-p\in\C+I^n\qquad\text{for every }n\ge1
\]
in the algebra of $\Forb(\F_N)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{thm:negative} from \cref{prop:encoding}]
In parallel over the enumeration and $h\ge3$, test whether $\mu_h(\F_N)\le\alpha$ by real quantifier elimination~\cite{qe}. All constraints at order $h$ are semialgebraic. By (i) no test succeeds on a halting input. If the search terminated on every nonhalting input, running this search alongside the machine would decide the halting problem. Fix a nonhalting input for which every test fails. Choose a triple from (ii) with $4/m<\varepsilon$ and $\alpha>1-\varepsilon$. This one family works for every $h$ and $n$.
\end{proof}

To prove \cref{prop:encoding} we record a computation by labeling vertices and pairs. We want a proportion $X$ of the vertices in each of several classes to be active, with successive time steps occupying sets of relative sizes $X/2,X/4,X/8,\ldots$. In one class each such set must contain a subset of mass $X^{26}$, measured relative to the whole class. Any finite accepting run fits for sufficiently small $X>0$. An infinite run forces $X=0$, so all the labels recording the computation disappear at equality.

We enforce the sizes by comparing, at a fixed vertex, the probabilities of two events on one more vertex. The edge rule penalizes the sum $D$ of the mean squared differences and rewards a designated set of relative size $c$. For a nonhalting machine we need two bounds on $c^2$ in terms of $D$. A numerical bound allowing for unreadable pair labels will give the density and stability in \cref{sec:extremal}. For the Taylor approximation in \cref{sec:uncolored} we need a certificate modulo $X^n$ with a constant independent of $n$.

The difficulty is that conditioning on a time step would divide by a mass that vanishes at the optimum. In \cref{sec:flow} we count pairs in two ways, retaining the probability of sampling the entire computation up to the current step. Each step then contributes a factor of $X$ to the remainder. The local rules check only one transition at a time. Following $n$ transitions requires a larger sample in the proof, but the same local rules suffice for every $n$. This is why we can fix the forbidden family before choosing $n$.

\subsection{Local rules for the computation}\label{d3:sec:protocol}

The $k_0=80$ vertex classes, called \emph{roles}, are $A_0,\ldots,A_{39}$ and $B_0,\ldots,B_{39}$. The first twelve on each side are the $K=24$ \emph{computation roles}. Each vertex carries a unary symbol, and each pair across the two sides carries a pair symbol. Use the uniform probability measure of total mass one on each role. We call arbitrary such records \emph{raw data}. Sample uniformly without replacement within each role, using fresh positions for products. As in \cref{sec:flags}, this gives a certificate cone $\C_{\rm data}$ with prescribed roles and multiplicative limits as all role sizes tend to infinity.

A vertex in a computation role is inactive, an active reserve filler or an active \emph{clock}. Only clocks belong to cells. They carry start and end flags and may also carry a mark in $B_0,B_1$, a quota bit in $A_0$ or a signal bit in $A_2$. Put
\[
 X\coloneqq\Pr_{A_0}(\text{active}),\qquad
 q\coloneqq\Pr_{A_2}(\text{signal}),\qquad
 b\coloneqq\Pr_{B_0}(\text{marked start}).
\]
A cross pair of clocks records their order or equality, the step relation in each direction and one entry of the computation, with the $A$-clock giving the time and the $B$-clock the tape position. We use one more bit for flow and specify the auxiliary bits in \cref{gates}. On valid samples every field outside its prescribed domain must be stored as blank. For bits the blank value is zero.

Use a deterministic machine with a semi-infinite tape and the input in its finite control. It starts at position zero on a blank tape and never moves left of zero. On halting it returns to zero and accepts there after at least one step. A tape label gives the symbol and the head state if present. Thus the new label at a position is determined by the old labels there and at the two neighbors, with a boundary symbol supplying no incoming head. Complete the update table arbitrarily on inconsistent inputs.

Call the data \emph{valid} if every sample of at most $h_0=40$ vertices per role admits the following description. The cells themselves are not recorded.
\begin{enumerate}
\item Assign the clocks to a finite linear order of cells. Steps form a subset of the consecutive forward pairs. Only the least cell may be a start and only the greatest an end. Neither flag is required and no cell has both. All visible flags, comparisons and steps must agree with this assignment.
\item Give each ordered pair of cells a tape label agreeing with every visible reading. A start row is initial, with the head at the start column. When the start and end cells both occur the end row has the accepting head at the start column.
\item Across each time step apply the update rule in every column for which both neighbors are available. A neighbor is available via a step, or as a boundary on the left at a start or on the right at an end.
\item Flow is allowed only between a clock of $A_0$ and a marked clock of $B_0$ in its successor cell. Read it as zero elsewhere. The mark, quota, signal, flow and auxiliary bits are otherwise free within their prescribed domains.
\end{enumerate}
These tests are effective and hereditary. Keep just the represented cells and the old steps between them, retaining each flag only if its cell survives. Removing an intermediate cell creates no step, hence no new update.

A \emph{prefix} through time $i$ uses one clock per computation role at each time $0,\ldots,i$, all on distinct positions. Require starts at zero, equality across opposite roles at each time and all cross steps between successive times. Write $\Pi_i$ for its indicator.

On valid data two prefixes agree wherever both are defined. To check the visible equalities, start with uniqueness of the start and test the representatives at two successive times together. Once the preceding cells agree, uniqueness of the successor forces the next cells to agree. An opposite representative witnesses agreement on the same side. The same argument includes fresh trials for membership or succession, even at the last time. Testing three times together propagates strict order to all earlier times.

On a nonhalting input no prefix reaches an end. Otherwise let $i$ be the first end and read the square array through time $i$, using one representative from each side at each time. Each entry and each update is forced by testing at most five times or columns with their representatives. The array records a genuine accepting run, since the head cannot pass position $i$ in $i$ steps. Conversely the actual run, finite or infinite, passes every local test by restriction.

\subsection{Comparing probabilities}\label{gates}

For each center role fix a partition of the forty opposite roles into ordered pairs. In each pair compare the probabilities of two events, one per role, each using the center $x$, a fresh vertex and their pair symbol. Write $d(x)$ for the difference and put $D\coloneqq\sum\E_x d(x)^2$, summing over center roles and their pairs. Pair unused roles in increasing order with two empty events. A comparison with a failed condition on $x$ is likewise empty.

We first specify the cell sizes. On each side the centers with indices $6,7$ compare active fractions along the two alternating matchings of the cycle on the twelve opposite computation roles in index order. This makes all active fractions on a side equal when the comparisons are exact. We shall equate the two sides below.

For a clock, the \emph{tail} in an opposite role consists of the clocks strictly later than itself and all reserve fillers. In each pair $(U,V)$ of opposite computation roles with indices $(2j,2j+1)$ use the following comparisons on both sides.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Center index & Event in $U$ & Event in $V$\\
\midrule
$2$ & start & start\\
$3$ & start & active nonstart\\
$4$ (nonend clock) & successor & successor\\
$5$ (nonend clock) & successor & tail excluding successors\\
\bottomrule
\end{tabular}
\end{center}
Thus the start takes half the active mass and each successor takes half the remaining mass. The reserve fillers allow a finite run to stop with positive mass left over.

The remaining clock comparisons concern marked vertices and quotas. At a nonend clock in $A_0$ compare its flow degree into $B_0$ with the marked mass of its cell in $B_1$. At a clock in $A_1$ compare the marked masses of its cell in $B_0,B_1$. At a marked nonstart clock in $B_0$ compare its flow degree into $A_0$ with the signal mass in $A_2$. At a clock in $B_1$ compare the quota mass of its cell in $A_0$ with this same signal mass.

Let $c$ be the mass of a reward bit in $B_{12}$. We need
\begin{equation}\label{gate:main}
       \Pr_U(\text{active})=X\quad\text{for every computation role }U,
       \qquad q=X^{K+2},\quad c=X^{K+1}b .
\end{equation}
The $K$ powers account for the $K$ representatives needed to extend a prefix. The other two powers in $q$ account for the receiving cell and for the factor left at each iteration in \cref{sec:flow}. We realize \eqref{gate:main} by one chain of comparisons.

Suppose $U,Z$ are events in distinct roles on one side and $V$ is an event on the other side, with probabilities $u,z,v$. To impose $z=uv$, take a further role $W$ on the side of $V$ and put a bit $P$ on pairs between the role of $U$ and $W$. At every vertex $x$ in the role of $U$ compare the mean of $P(x,\cdot)$ in $W$ with $\ind_U(x)v$, the probability of seeing $U$ at $x$ and $V$ at the new vertex. This comparison applies even when $\ind_U(x)=0$. At every vertex of $W$ compare the reverse mean with $z$. Subtracting the averages cancels the bit and gives $z-uv$ up to sign, even as a coefficient identity. Conversely, when $z=uv$, independent bits with conditional probabilities $\ind_U(x)v$ realize both comparisons in the limit.

Let $G_0$ be the sure event in $A_{13}$ (no stored bit), $G_1$ activity in $A_0$, $G_2,\ldots,G_{25}$ new bits in $A_{14},\ldots,A_{37}$ respectively, and $G_{26}$ the signal in $A_2$. For $0\le j\le25$ multiply $G_j$ by activity in $B_2$ to obtain $G_{j+1}$, using $W=B_{13+j}$. The first step equates the two active fractions. Finally multiply the marked start in $B_0$ by $G_{25}$ to obtain the reward, using $W=A_{39}$. The only centers used twice in different parts of the construction are $A_0$ and $B_0$. Their new pairs $(2,14)$ and $(37,39)$ are disjoint from $(0,1)$ and $(0,2)$, respectively. This specifies all tests in $D$.

\subsection{The size of the active set}\label{sec:erasures}

In \cref{d3:sec:limit} we will recover the computation from a triple system. Some cross pairs may have ambiguous readings. Call these pairs \emph{erased}, and assume that every set meeting all roles and containing no erased pair carries valid data. Put
\[
   \lambda\coloneqq\max_{i,j}\Pr_{A_i,B_j}(\text{the pair is erased}).
\]
We call a limit of such records, with $\lambda$ also converging, a \emph{limit with erasures}. All probabilities and comparisons use the full roles, including the symbols assigned to erased pairs. A fixed sample with prescribed roles fails validity with probability $O(\lambda)$. Indeed, add one fresh vertex per role and take a union bound over the cross pairs. Erasures play no part in the flag algebra of raw data.

\begin{lemma}[The active proportion]\label{act:lem:true}
The blank data with $X=0$ are valid and have $D=0$. If the machine halts, valid limits with $D=0$ and $c>0$ exist for arbitrarily small positive $X$. If the machine does not halt, every limit with erasures satisfies
\[
                          X^{78}\le C(D+\lambda).
\]
The constant is independent of the colors introduced later and of the Taylor order.
\end{lemma}

\begin{proof}
Write $a_i\coloneqq 2^{-i-1}$. The all-blank choice is immediate. For a run accepting at time $\ell\ge1$, choose $X>0$ so small that $q=X^{26}<a_\ell X$. In every computation role use the actual cells with masses $p_i=a_iX$ for $0\le i\le\ell$, active reserve mass $a_\ell X$ and inactive mass $1-X$. Thus the tail after time $i$ has mass $p_i$, as required. Put signal mass $q$ in the first cell of $A_2$ and quota mass $q$ in every cell of $A_0$. In both $B_0,B_1$ mark mass $t_i$ at time $i$, where
\[
               0<t_\ell<p_\ell,\qquad t_i=(q/p_i)t_{i+1}\quad(i<\ell).
\]
Then $0<t_i<p_i$ throughout. Between an $A_0$ clock at time $i$ and a marked $B_0$ clock at time $i+1$ take the flow bit with probability $q/p_i$. Each sender has flow degree $q$ and each receiver has degree $t_i$. Realize the chain as in \cref{gates}, so $c=X^{25}t_0>0$. Use independent vertices and conditionally independent pair trials. The residuals vanish in the limit by conditioning on the center. Each bounded sample frequency has vanishing variance since disjoint samples are independent, so diagonal selection gives a deterministic approximating sequence.

Suppose the machine does not halt. For finite data satisfying the erasure condition let $N_{\min}$ be the smallest role size and $D_{\rm emp}$ the sum of the mean squares of the empirical residuals. Put $\eta=(D_{\rm emp}+\lambda+N_{\min}^{-1})^{1/3}$. We prove $X^{26}=O(\eta)$, so we may assume $\eta$ is small. Call a vertex good if all its residuals have absolute value at most $\eta$ and its erased neighbors occupy at most an $\eta^2$ fraction of each opposite role. By Markov's inequality the exceptional fraction in each role is $O((D_{\rm emp}+\lambda)/\eta^2)=O(\eta)$.

We build a prefix one vertex at a time, up to time $J=\lceil\log_2(1/\eta)\rceil$. First choose one auxiliary representative per role. Throughout, a choice is admissible if the vertex is fresh, good and forms no erased pair with earlier choices. At any step the excluded fraction in each role is at most
\[
        O(\eta)+(k_0+K(J+1))(\eta^2+1/N_{\min})=O(\eta),
\]
since $N_{\min}^{-1}\le\eta^3$ and $J\eta=O(1)$. Thus we can choose all auxiliary representatives. They ensure validity of every subsequent selection, even with one further admissible trial.

Write $\simeq$ for equality up to $O(\eta)$. All masses refer to full roles. Averaging the comparisons gives \eqref{gate:main} to this accuracy since the exceptional fraction is $O(\eta)$ and the chain has fixed length. For each pair $(U,V)$ in the table the start masses agree and sum to the active mass of $V$ to the same accuracy, so both are $a_0X+O(\eta)$.

Choose a start in each computation role and then one successor per role at each step. By uniqueness of the start and successor, each completed round gives a prefix, which cannot reach an end. At time $j$ read the tail mass $T_j$ in $V$ and the successor masses $s_{j+1}^U,s_{j+1}^V$ from opposite representatives. For each event the representatives agree on admissible trials, hence their estimates differ by $O(\eta)$. The initial tail consists of the active nonstarts on these trials, so by the last two rows of the table,
\begin{equation}\label{prefix:cells}
 T_0\simeq X/2,\qquad s_{j+1}^U\simeq s_{j+1}^V\simeq T_j/2,\qquad
 T_{j+1}\simeq T_j-s_{j+1}^V .
\end{equation}
Only the last relation requires the next round. On admissible trials the next cell consists precisely of the successors, with no intervening cell. Thus $T_{j+1}=T_j/2+O(\eta)$. The errors sum geometrically, giving cell masses $a_jX+O(\eta)$ and successor masses $a_{j+1}X+O(\eta)$ uniformly in $j$.

If some role has no admissible start, its start mass is $O(\eta)$, so $X=O(\eta)$. Otherwise let $i$ be the last completed time. If $i<J$, some role has no admissible successor. Even in a partially completed round only an $O(\eta)$ fraction is excluded, so $a_iX=2a_{i+1}X=O(\eta)$. This also holds at $i=J$ since $a_J\le\eta$. Thus the last cell in $A_0$ has mass $O(\eta)$. Comparing its quota mass with $q$ at the $B_1$ representative gives $X^{26}\simeq q\simeq0$.

Cubing gives $X^{78}\le C(D_{\rm emp}+\lambda+N_{\min}^{-1})$. In the empirical squares, requiring the two independent trials to be disjoint costs $O(1/N_{\min})$ by the collision bound. Hence $D_{\rm emp}\to D$, as required.
\end{proof}

\subsection{Following a marked vertex back to the start}\label{sec:flow}

In the accepting model we have $p_it_i=qt_{i+1}$ by counting the flow in \cref{fig:flow} at its two ends. Dividing by $p_i$ would recover $t_i$ from $t_{i+1}$, but $p_i$ vanishes at the blank optimum. We keep the prefix in both counts instead.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \definecolor{receive}{RGB}{35,85,115}
  \definecolor{send}{RGB}{154,75,22}
  \draw[receive,fill=receive!10,line width=.65pt] (0,0) rectangle (5.4,.72);
  \node at (2.7,.36) {All clocks in $A_0$ at time $i$};
  \draw[black!65,fill=white,line width=.65pt] (9.55,0) rectangle (12.25,.72);
  \draw[send,fill=send!19,line width=.7pt] (9.55,0) rectangle (10.72,.72);
  \node[text=send!85!black] at (10.135,.36) {$t_{i+1}$};
  \draw[decorate,decoration={brace,amplitude=3.5pt,raise=2pt},receive] (0,.72) -- (5.4,.72);
  \draw[decorate,decoration={brace,amplitude=3.5pt,raise=2pt},black!70] (9.55,.72) -- (12.25,.72);
  \node at (2.7,1.27) {Cell $i$ of mass $p_i$};
  \node at (10.9,1.27) {Cell $i+1$ of mass $p_{i+1}=p_i/2$};
  \draw[-{Stealth[length=3mm,width=2mm]},line width=1pt,black!85] (9.45,.36) -- (5.5,.36)
         node[midway,above=2pt] {flow};
  \node at (2.7,-.41) {Each receives $t_i$};
  \node at (10.9,-.41) {Each marked clock in $B_0$ sends $q$};
\end{tikzpicture}
\caption{Flow from marked clocks at time $i+1$ to all clocks in $A_0$ at time $i$. Counting at the two ends gives $p_it_i=t_{i+1}q$.}
\label{fig:flow}
\end{figure}

Suppose throughout that the machine does not halt. We work in the algebra of arbitrary raw data. Let $\mathcal B$ consist of statistics whose coefficients vanish on valid data at some finite extension order. Validity is hereditary, so this is an ideal. On limits with erasures each member is $O(\lambda)$ by the sampling observation in \cref{sec:erasures}.

Let $\mathcal U$ be the span of the statistics $\E[Jd(x)]$, where $d(x)$ is any row residual and $J$ is an indicator on a fixed list including $x$ but disjoint from the fresh trials of $d$. This too is an ideal, since any additional factor can be included in the weight by linearity. For each $U\in\mathcal U$ there is a constant $C_U$ with
\begin{equation}\label{d3:eq:datavar}
                         C_UD-U^2\in\C_{\rm data}.
\end{equation}
Indeed, rooting the positions of $J$ gives
\[
 \E d(x)^2-(\E Jd(x))^2
       =\E(1-J)d(x)^2+\E\big(Jd(x)-\E Jd(x)\big)^2 ,
\]
with the unrooted mean on fresh positions. Both terms are flag squares after splitting over root types. Now use Cauchy--Schwarz on the finite linear combination.

Write $\equiv$ for equality modulo $\mathcal U+\mathcal B$. The equations in \eqref{gate:main} hold already modulo $\mathcal U$. Indeed each multiplication error is a difference of averaged residuals, and we can substitute along the chain since $\mathcal U$ is an ideal. For expressions rooted at a prefix through time $i$, write $F\equiv_i G$ when $\E[\Pi_iJ(F-G)]\equiv0$ for every bounded weight $J$ on the prefix and any further positions outside the trials of $F,G$. Thus a comparison at a representative, or an identity on valid samples, may be used inside a product by putting all other trials in $J$.

We may now repeat the calculation in \eqref{prefix:cells} with $\equiv_i$ in place of $\simeq$. The first two rows of the table give start mass $a_0X$ even without a prefix, modulo $\mathcal U$. For a pair $(U,V)$ in the table write $T_j$ for the tail mass in $V$ at time $j$. For $0\le j\le i$ the last two rows give
\[
       s_{j+1}^U\equiv_i s_{j+1}^V,\qquad
       s_{j+1}^U\equiv_i T_j-s_{j+1}^V .
\]
The centers differ, but on valid data the representatives at time $j$ give the same reading on a fresh trial in the opposite role. Also $T_0\equiv_i X/2$ and $T_{j+1}\equiv_i T_j-s_{j+1}^V$ for $j<i$, since the prefix already contains the next cell in these steps. Thus the fresh mass of cell $j\le i$ in every computation role is congruent to $a_jX$, and $s_{i+1}^U\equiv_i a_{i+1}X$.

Fix a prefix through time $i$. Let $u_i$ and $u_i^+$ be the marked masses in $B_0$ in the last cell and its successor, respectively. Put
\[
                    H_i\coloneqq X\E[\Pi_i u_i].
\]
Any choice of starts gives a prefix at time zero. Thus $H_0\equiv X(a_0X)^K b\equiv a_0^K c$ by the start comparisons.

Count the flow on two fresh positions in $A_0,B_0$ as in \cref{fig:flow}. At the receiving end weight the comparison by membership in the last cell of $A_0$. Its mass is congruent to $a_iX$, and the $A_1$ comparison identifies the marked mass of that cell in $B_1$ with $u_i$. At the sending end weight by the marked successor event in $B_0$. Uniqueness of the predecessor ensures that we count exactly the same pairs. Each weight uses only the prefix and the center, leaving the other position free. Hence
\[
                        a_i X u_i\equiv_i q u_i^+ .
\]
Since $q\equiv X^{K+2}$, we obtain
\begin{align*}
 a_i a_{i+1}^K H_i
 &\equiv X^2\E\big[\Pi_i u_i^+(a_{i+1}X)^K\big]\\
 &\equiv X^2\E\Big[\Pi_i u_i^+\prod_U s_{i+1}^U\Big]
 \equiv X H_{i+1}.
\end{align*}
Indeed the product chooses one successor in every computation role, with a separate marked successor in $B_0$ for $u_i^+$. On valid samples all these choices lie in the same next cell, giving the extended prefix and its marked trial. Thus $H_i\equiv r_i X H_{i+1}$ with $r_i=(a_i a_{i+1}^K)^{-1}$, without dividing by $X$.

\begin{lemma}[The two uses of the computation]\label{d3:lem:protocol}
For a nonhalting machine there is a constant $C_0$, independent of the number of colors and of $n$, such that $c^2\le C_0(D+\lambda)$ on every limit with erasures. In the raw data algebra, for every $n\ge2$,
\begin{equation}\label{d3:eq:protocol}
 c=c_n+X^nY_n+E_n,\qquad C_0D-c_n^2=S_n+T'_n ,
\end{equation}
where $E_n\in\mathcal B$, $S_n\in\C_{\rm data}$ and $T'_n\in(X^n)$. On limits with erasures satisfying $D=\lambda=0$ all computational and auxiliary data are blank almost surely, and $c_n=0$.
\end{lemma}
\begin{proof}
Only the first step of the recursion can produce an error without a factor of $X$. Fix $c_1\in\mathcal U$ with $c-c_1-a_0^{-K}r_0XH_1\in\mathcal B$. Iterating another $n-1$ times gives the first identity in \eqref{d3:eq:protocol} with $c_n=c_1+XU_n$, $U_n\in\mathcal U$ and $Y_n$ a constant multiple of $H_n$.

By \eqref{d3:eq:datavar} choose $A,B_n>0$ with $AD-c_1^2,B_nD-U_n^2\in\C_{\rm data}$. Adding $(c_1-XU_n)^2$ to twice the first certificate and $2X^2$ times the second gives
\[
                   (2A+2B_nX^2)D-c_n^2\in\C_{\rm data}.
\]
For any fixed $C_0>2A$, the polynomial $C_0-2A-2B_nX^2$ has a square root modulo $(X^n)$ by truncation at zero. Multiplying the corresponding square by $D$ and adding proves the second identity.

For the numerical bound only the first step is needed. Suppose $\delta=D+\lambda\le1$. By \cref{act:lem:true} and \eqref{d3:eq:datavar} each computation role has active mass $X+O(\sqrt D)=O(\delta^{1/78})$. The event $\Pi_1$ requires two active vertices in each of the $K=24$ roles. By multiplicativity on disjoint positions,
\[
 0\le XH_1=X^2\E[\Pi_1u_1]\le X^2\Pr(\Pi_1)=O(\delta^{50/78}).
\]
Since $50/78>1/2$ and $c_1^2\le AD$, we have $c=c_1+a_0^{-K}r_0XH_1+O(\lambda)=O(\sqrt\delta)$. Increase $C_0$ to cover this bound and the case $\delta>1$ before choosing $Q$.

On every limit with erasures the sum of the probabilities of nonblank original symbols over all roles and role pairs is
\begin{equation}\label{blank:bound}
                         O(X+\sqrt D+\lambda).
\end{equation}
Indeed, outside invalid samples every nonblank computation field requires activity. The chain gives the same bound for all auxiliary bits by \eqref{d3:eq:datavar}, since $b\le X+O(\sqrt D+\lambda)$. Each auxiliary pair bit has mean within $\sqrt D$ of its output by the comparison at $W$. This proves \eqref{blank:bound}. If $D=\lambda=0$, then $X=0$ and $c_n=0$ by \cref{act:lem:true} and \eqref{d3:eq:datavar}.
\end{proof}

\subsection{The edge rule and the forbidden family}\label{d3:sec:code}

We now encode the comparisons by triples. Two independent signs of mean $d$ disagree with probability $(1-d^2)/2$. At a center $a$ and a comparison pair $(j,l)$ use the signs $2\ind_{E_j}-1$ on $j$ and $1-2\ind_{E_l}$ on $l$, where $E_j,E_l$ are the two events. With equal role masses their combined mean is the residual. We refine each sign by a key in $\mathbb Z/d_0\mathbb Z$, giving $Q=2d_0$ directed colors. The two directions of a cross pair have their own colors.

Give each datum a sublabel in $[M]$, where $M=Q^2$. The reason for taking $M$ large is that the loss from the comparisons and the reward enter \eqref{d3:eq:reserve} as $D/Q-8c^2/M$, up to a common factor. A \emph{complete model} uses valid data and arbitrary sublabels. We want to recover both from the colors, while keeping the key at either endpoint uniform when the other sublabel is uniform.

Encode the original unary symbols of both endpoints and the pair symbol by an integer $0\le e<B$ depending injectively on this record for each role pair. Take $R_0=\lceil Q^{2/3}\rceil$ with $BR_0\le d_0$. For $r=0,1,2$ let $D_r(s)$ be digit $r$ of $s-1$ in base $R_0$, and put $D_r=0$ at all other indices modulo $40$. On $A_i,B_j$ with sublabels $s,t$ set $r=j-i$ and $h=s+t-2$. Use the keys
\[
                k_A=h+e+B D_r(s),\qquad k_B=h-BD_{r-3}(t)
                          \pmod{d_0}.
\]
At most one digit occurs in $k_A-k_B$. Thus the difference determines $e$ and that digit, and one neighbor in each opposite role supplies all three digits. Given the center's sublabel and the original records, its key depends on the opposite sublabel only through $h$. Independent uniform sublabels therefore make the key uniform even given the sign, since $d_0\mid M$.

We can now specify the triples. For a positive integer $L$ put $m=2LQ$, with $12\mid m$, and add $m$ marker roles, split into two halves corresponding to the data sides. Partition each half into $Q$ blocks of size $L$, indexed by the directed colors. For each data role $i$ fix a perfect matching $M_i$ on the marker roles. We choose these matchings in \cref{d3:sec:core} so that they determine the names of the roles. A triple is present in the following cases, with all other triples absent.
\begin{enumerate}
\item Three markers have three distinct roles. A datum of role $i$ and two markers require distinct marker roles whose pair is outside $M_i$.
\item Two data vertices and a marker require distinct data roles. If the data are on the same side every marker is allowed. Otherwise omit the block in each half specified by the directed color at that side.
\item For three data vertices meeting both sides, the one alone on its side is the center. Accept exactly when its two neighbors have different comparison pairs or different directed colors as read from the center.
\item For three data vertices on one side with roles $i,i,j$, $j\ne i$, accept if the two vertices in $i$ have different sublabels.
\item Also accept two vertices in $B_{12}$ each carrying the reward bit and sublabel $1$, together with a vertex in $B_{13}$ of sublabel $1$. These \emph{reward triples} are disjoint from the preceding case since both vertices in $B_{12}$ have the same sublabel.
\end{enumerate}
Roles may be empty. Forget all labels, retaining only the ordinary simple triple system. Restriction preserves the description. A \emph{raw model} uses the same rules but permits a failure of the computation tests. It may also have arbitrary keys. Signs are always determined by the comparison events.

A \emph{presentation} of a triple system is a complete model on the same vertex set containing all its edges. Thus we may add edges to obtain a presentation. For $N\ge3$ and $m>k_0$, let $\F_N$ consist of all $N$-vertex triple systems $F$ that admit no presentation and satisfy
\[
                   \delta_1(F)\ge(1-4/m)\binom{N-1}{2}.
\]
Write $\HH^{(N)}\coloneqq\Forb(\F_N)$. All complete models belong to this class by restriction. Every member of $\F_N$ is connected, since a vertex in a component of size at most $N/2$ has normalized degree below $1/4$. A small subset of an allowed host need not admit a presentation. In \cref{d3:sec:core} we use the minimum degree of the pruned host to enlarge any such subset to a dense $N$-set.

\section{The extremal construction and edit stability}\label{sec:extremal}

We first compute the density of the blank model. A halting computation earns a reward. For a nonhalting machine we show in \cref{d3:sec:reserve} that the loss from uneven color frequencies covers the reward up to an error from erased pairs. In a dense member of $\HH^{(N)}$ we recover a common partition from local presentations and charge these erasures to missing triples.

\subsection{The density of a model}\label{d3:sec:mass}

Recall that $k_0=80$ and $m=2LQ$, with $Q$ even and $12\mid m$. Write $w=(x,y)$ for the vector of role sizes as proportions of the whole vertex set, with $x_i$ for data role $i$ and $y_j$ for marker role $j$. Let
\[
 X_A\coloneqq\sum_{i\in A}x_i,\quad X_B\coloneqq\sum_{i\in B}x_i,\quad
 X_{\rm tot}\coloneqq X_A+X_B,\quad Y\coloneqq\sum_j y_j=1-X_{\rm tot}.
\]
Sample roles independently with law $w$, then sample within each role with total mass one. For coefficient identities we treat $w$ as indeterminates subject to $X_{\rm tot}+Y=1$. The coefficients are statistics in the normalized data algebra of \cref{d3:sec:protocol}, now including sublabels and keys.

We need to weight conditional probabilities by the role masses before squaring their sum. Let $\mathcal P_{\rm data}$ consist of finite sums of terms
\begin{equation}\label{eq:polynomial-data}
       w^\nu\left[\left(\sum_j p_j(w)u_j\right)^2\right]_{\rm data},
\end{equation}
where $\nu$ is a nonnegative integer vector, the $p_j$ are real polynomials and the $u_j$ are flag functions on common ordered data roots with prescribed roles. The brackets average over the roots, using disjoint extensions. Rooting every position gives type indicators. Concatenating root lists and splitting according to the joint root type gives closure under products. Thus $\mathcal P_{\rm data}$ is a preordering containing the role masses and $\C_{\rm data}$. In \cref{d3:sec:lift} we convert \eqref{eq:polynomial-data} into ordinary flag squares after multiplication by a monomial in the role masses.

For data role $i$ let $X_{\bar i}$ be the mass of the opposite side, $S_i$ the mass of the other $39$ roles on its own side, and $\mathcal P_i$ the partition of the opposite roles into comparison pairs. For a center $a$ in $i$ and $P\in\mathcal P_i$, let $v_{i,P,\ell}(a)$ be the probability that a fresh vertex lies in $P$ and has color $\ell$ as seen from $a$. Write $U_P=\sum_{j\in P}x_j$ and let $B_{i,\ell}$ be the marker block omitted on the side of $i$ for this color. Put
\[
 z_{i,P,\ell}(a)=v_{i,P,\ell}(a)-U_P/Q,\qquad
 d_{i,\ell}=\sum_{j\in B_{i,\ell}}(y_j-Y/m).
\]
For the mass $x_{i,s}$ of sublabel $s$ in $i$ put $\zeta_{i,s}=x_{i,s}-x_i/M$. Writing $\int_i$ for the average over $a$ in $i$ multiplied by $x_i$, define
\[
 Z_2=\sum_{i,P,\ell}\int_i z_{i,P,\ell}^2,\qquad
 C_2=3\sum_i S_i\sum_s\zeta_{i,s}^2.
\]
Both belong to $\mathcal P_{\rm data}$. Indeed $z_{i,P,\ell}=\sum_{j\in P}x_j(u_{j,\ell}-1/Q)$, where $u_{j,\ell}$ tests color $\ell$ on a neighbor in $j$ at root $a$. The squares in $C_2$ have empty roots.

We shall also use a template $T^+$ depending only on the roles. Allow every triple of data vertices and ignore the two omitted marker blocks on cross pairs, keeping all other rules for triples meeting a marker. Write $P^+$ for its density and $e_3$ for the third elementary symmetric polynomial. Put
\begin{align*}
 P^+(w)&=6e_3(w)-6e_3(x)-6\sum_i x_i\sum_{\{j,l\}\in M_i}y_jy_l+X_{\rm tot}^3,\\
 P_0(w)&=P^+(w)-X_{\rm tot}^3-\frac6Q X_AX_BY+3(1-1/M)\sum_i x_i^2S_i\\
 &\hspace{2em}{}+3\sum_i x_i\left(X_{\bar i}^2-\frac1Q\sum_{P\in\mathcal P_i}U_P^2\right).
\end{align*}
The density $p^{\,0}$ of a raw model without the reward satisfies
\begin{equation}\label{d3:eq:countmass}
 p^{\,0}=P_0(w)-3Z_2-C_2-6\sum_{i,P,\ell}\int_i z_{i,P,\ell}d_{i,\ell}.
\end{equation}
Indeed, at uniform color frequencies the two omitted blocks together cost $6X_AX_BY/Q$, since the two halves partition the markers. The correction is the last term in \eqref{d3:eq:countmass}, as $\sum_\ell z_{i,P,\ell}=0$. On one data side the two vertices in $i$ must have different sublabels, and $\sum_s x_{i,s}^2=x_i^2/M+\sum_s\zeta_{i,s}^2$. For data triples meeting both sides the two neighbors of the center fail the test exactly when they agree in pair and color. For a given pair $P$ this has probability $\sum_\ell v_{i,P,\ell}^2=U_P^2/Q+\sum_\ell z_{i,P,\ell}^2$.

Take $w_*$ maximizing $P_0$ on the segment
\[
 x_i=a/m,\qquad y_j=(1-k_0a/m)/m,\qquad 1/4\le a\le3/4,
\]
and let $\alpha\coloneqq P_0(w_*)$. Write $x_*,y_*$ for the two common coordinates. This choice makes sense for every $m>k_0$.

Use $w_*$ and independent uniform sublabels in the blank model and, if the machine halts, in the accepting model of \cref{act:lem:true}. Since $D=0$, at almost every center the two signs in each comparison pair are equally frequent. By \cref{d3:sec:code} each color then has frequency $1/Q$ within its pair. Thus $Z_2=C_2=0$ and $p^{\,0}=\alpha$. The blank model attains $\alpha$ and the accepting model gains $3x_*^3(c/M)^2/M>0$. Every sample is a complete model and disjoint samples are independent, so the same variance argument gives deterministic sequences with these limits.

For \cref{prop:encoding} enumerate positive integers $L,Q,N$ with $Q$ even, $12\mid m$, $m>2k_0$ and $N\ge3$. Check the alphabet bound and retain the matchings of \cref{d3:sec:core} only when pairwise edge-disjoint with trivial setwise stabilizer. The restriction of $P_0$ to the segment is a rational polynomial of degree at most three. Its maximum occurs at an endpoint or a root of a nonzero derivative of degree at most two. Keep only $0<\alpha<1$. These tests are effective, as is listing $\F_N$ by checking all assignments of the finite records. The accepting model proves (i) for every retained choice.

For (ii) fix a nonhalting machine. Take $L$ sufficiently large, then $Q$ sufficiently large in terms of $L$ and the alphabet, and finally $N$ sufficiently large in terms of both. We choose the power $n$ of the vanishing ideal only after fixing $\F_N$.

\begin{lemma}\label{d3:lem:mass}
For $Q$ sufficiently large the maximizer on the segment is unique,
\[
 x_*=\frac1{2m}+O_{k_0,L}(m^{-2}),\qquad y_*=\frac{1-k_0x_*}{m},\qquad
 \alpha=1-\frac3m+\frac{2+3k_0/4}{m^2}+O_{k_0,L}(m^{-3}),
\]
and $[\mathbb Q(\alpha):\mathbb Q]\le2$. Put $\delta w=(\delta x,\delta y)=w-w_*$. If $\|w\|^2\le200/m$, then $\alpha-P_0(w)\ge2\|\delta w\|^2$ and every raw limit with these proportions satisfies
\begin{equation}\label{d3:eq:massrem}
           \alpha-p^{\,0}\ge\tfrac32\|\delta w\|^2+2Z_2+C_2.
\end{equation}
For every $n\ge2$ the difference in \eqref{d3:eq:massrem} belongs to $\mathcal P_{\rm data}$ modulo the ideal $\mathcal J_n$ generated by the individual $n$th powers of the coordinates of $\delta w$.
\end{lemma}

\begin{proof}
On the segment, the identity $6e_3(w)=1-3\sum_j w_j^2+2\sum_j w_j^3$ gives
\[
 P_0(w)=1-3/m+\bigl(2+3k_0(a-a^2)\bigr)/m^2+O_{k_0,L}(m^{-3}).
\]
Indeed the matching loss is $3k_0a/m^2+O_{k_0,L}(m^{-3})$ and all other corrections to $6e_3(w)$ are $O_{k_0,L}(m^{-3})$. The expansion holds coefficientwise in $a$, so for large $m$ there is a unique maximum at $a=1/2+O_{k_0,L}(1/m)$. The derivative has degree at most two. At $w_*$ the partial derivatives agree within the markers and within the data roles, since the matchings are perfect, the two sides have equal size and each opposite role occurs once in each pairing. Stationarity along the segment therefore gives stationarity on the whole simplex.

On $\|w\|^2\le200/m$ the tangent Hessian of $P_0$ is $-6\operatorname{Id}+o(1)$ in operator norm. The cubic power sum contributes at most $12\max_j w_j$. Each matching form $\sum_{\{j,l\}\in M_i}y_jy_l$ has Hessian of norm one and gradient of norm $\|y\|$, so all matching terms together contribute $O_{k_0}(X_{\rm tot}+\|y\|)$. The remaining corrections involve only the $k_0$ data coordinates after substituting $Y=1-X_{\rm tot}$ and contribute $O_{k_0}(X_{\rm tot}+1/Q)$. Integrating along the segment from $w_*$ to $w$ gives $\alpha-P_0(w)\ge2\|\delta w\|^2$ with positive definite quadratic part in the difference.

In \eqref{d3:eq:countmass} use
\[
  3z^2+6zd=2z^2+(z+3d)^2-9d^2,\qquad
  \sum_\ell d_{i,\ell}^2\le L\sum_j(y_j-Y/m)^2\le L\|\delta y\|^2.
\]
The two inequalities follow by Cauchy--Schwarz on disjoint blocks and orthogonal projection off the constants. There are $20$ pairs per center, so the loss is at most $180L X_{\rm tot}\|\delta y\|^2\le\|\delta w\|^2/2$ since $X_{\rm tot}\le\sqrt{k_0}\|w\|=o(1)$. This proves \eqref{d3:eq:massrem}.

The same calculation works modulo $\mathcal J_n$. The block and projection inequalities are sums of squares. For $\alpha-P_0-2\|\delta w\|^2$ complete squares in tangent coordinates as in \cref{cor:hessian}. The series truncate since every monomial in $\delta w$ of degree greater than $(m+k_0)(n-1)$ lies in $\mathcal J_n$. Any scalar polynomial strictly positive at $w_*$, such as $1/2-180L X_{\rm tot}$, likewise has a square root modulo $\mathcal J_n$.
\end{proof}

\subsection{The cost of the reward}\label{d3:sec:reserve}

Write $t_i$ for the proportion of sublabel $1$ in role $i$ and $r$ for the proportion in $B_{12}$ with both this sublabel and the reward bit. Thus $p_{\rm raw}-p^{\,0}=3x_{B_{12}}^2 x_{B_{13}}r^2t_{B_{13}}$. Put $\xi=t_{B_{12}}-1/M$ and $\upsilon=t_{B_{13}}-1/M$. We first bound the gain from concentrating the reward on sublabel $1$. The inequality
\begin{equation}\label{d3:eq:bonus}
 r^2t_{B_{13}}\le 2c^2/M+\xi^2+\upsilon^2
\end{equation}
has a certificate for arbitrary raw data. Indeed, completing two squares gives
\[
 \frac{2r^2}{M}+\frac r2(\xi^2+\upsilon^2)-r^2t_{B_{13}}
   =r^2(t_{B_{12}}-r)+\frac r2\big((r-\xi)^2+(r-\upsilon)^2\big).
\]
The weights $r$, $t_{B_{12}}-r$ and $1-r/2$ have nonnegative coefficients, as do both factors of $c^2-r^2=(c-r)(c+r)$. This proves \eqref{d3:eq:bonus}.

Assume $\|w\|^2\le200/m$ and $|x_i/x_*-1|\le1/20$ for all data roles. The following estimates also hold in $\mathcal P_{\rm data}$ modulo $\mathcal J_n$, by the square root observation above.

For a comparison $P=(j,j')$ at a center $a$ in $i$, write $s_j,s_{j'}$ for the means of $2\ind_E-1$ before reversing the second sign. If $\epsilon_\ell$ is the sign of color $\ell$, then the residual $d(a)=(s_j-s_{j'})/2$ satisfies
\[
 2x_*d(a)=\sum_\ell\epsilon_\ell z_{i,P,\ell}(a)-\delta x_j s_j+\delta x_{j'}s_{j'}.
\]
Cauchy--Schwarz on these $Q+2$ terms bounds $4x_*^2d(a)^2/(Q+2)$ by $\sum_\ell z_{i,P,\ell}(a)^2+(\delta x_j)^2+(\delta x_{j'})^2$. For the certificate, $1-s_j^2$ is four times the probability of a negative followed by a positive sign in two fresh trials at $a$, which we may include in the roots. Since $x_i\ge x_*/2$, $Q\ge2$ and the pairs partition the opposite roles, averaging and summing gives
\begin{equation}\label{eq:residual-cost}
 Z_2\ge \frac{x_*^3}{Q}D-X_{\rm tot}\|\delta x\|^2.
\end{equation}
Also $C_2\ge20x_*^3(\xi^2+\upsilon^2)$ since $S_i\ge39\cdot19x_*/20$. In \eqref{d3:eq:massrem} use one copy of $Z_2$ for \eqref{eq:residual-cost} and half of $C_2$ to cover the $\xi^2+\upsilon^2$ term of \eqref{d3:eq:bonus}. Since $3x_{B_{12}}^2x_{B_{13}}\le4x_*^3$ and $X_{\rm tot}<1/2$, we obtain
\begin{equation}\label{d3:eq:reserve}
 \alpha-p_{\rm raw}\ge
 \|\delta w\|^2+Z_2+\tfrac12 C_2+x_*^3\left(\frac{D}{Q}-\frac{8c^2}{M}\right).
\end{equation}
The difference belongs to $\mathcal P_{\rm data}$ modulo $\mathcal J_n$. We now apply the two parts of \cref{d3:lem:protocol}.

\begin{lemma}\label{d3:lem:local}
Suppose the machine does not halt and $Q>16C_0$. In the region specified above, every limit with erasures satisfies
\[
 \alpha-p_{\rm raw}\ge\|\delta w\|^2+Z_2+\tfrac12 C_2+
 x_*^3\left(\frac{D}{2Q}-\frac{8C_0}{M}\lambda\right).
\]
For arbitrary raw data and each $n\ge2$ there is a coefficient identity
\begin{equation}\label{d3:eq:rawid}
 \alpha-p_{\rm raw}=S+T-\frac{8x_*^3}{M}(c+c_n)E_n,
\end{equation}
where $S\in\mathcal P_{\rm data}$ and $T$ is a sum of multiples of the individual $n$th powers of the coordinates of $w-w_*$ and of $X$.
\end{lemma}
\begin{proof}
For the first assertion apply $c^2\le C_0(D+\lambda)$ from \cref{d3:lem:protocol} to \eqref{d3:eq:reserve} and recall $M=Q^2$. For the second, use \eqref{d3:eq:protocol} to write
\[
 c^2=c_n^2+(c+c_n)(X^nY_n+E_n).
\]
Now $C_0D-c_n^2$ is certified modulo $(X^n)$ and $1/Q-8C_0/M>0$. This gives \eqref{d3:eq:rawid}.
\end{proof}

\subsection{Recovering the partition}\label{d3:sec:core}

We choose pairwise edge-disjoint perfect matchings $M_i$ whose family has trivial setwise stabilizer. We adapt the proof of Li and Liu~\cite[Lemma~3.1]{univ}. Number the data roles from $1$ to $k_0$ in order, $A$ before $B$. Write $u=m/2$ and label the markers $a_i,b_i$ for $i\in\mathbb Z/u\mathbb Z$. In $M_j$ match $a_i$ to $b_{i+c_j}$, where $c_1=0$, $c_2=1$ and $c_j=30j+4$ for $j\ge3$. In $M_3$ cyclically permute the partners at $0,6,18$, adding $6,12,-18$ to these offsets. For large $u$ the matchings are disjoint.

Only $M_1\cup M_2$ is Hamiltonian. In any other pair two steps preserve the index modulo two or three, since $6\mid u$ and all offsets for $j\ge3$ are even and congruent to one modulo three. Number $a_i,b_i$ on the cycle by $2i,2i-1$. Only $M_3$ has several chord lengths. Its three exceptional chords have distinct lengths below $u$, different from the common length, so each is fixed. A rotation fixing a nondiameter is trivial and the first two midpoints differ by $18$ modulo $u$, excluding reflections.

We compare links in $T^+$. Suppose $\max_j w_j\le2/m$. Then $P^+-P_0$ is a cubic in the data masses plus $6X_AX_BY/Q$, so it is $O_{k_0,L}(m^{-3})$ with each partial derivative $O_{k_0,L}(m^{-2})$. Uniformly in the role $j$, the normalized degree in $T^+$ satisfies
\begin{equation}\label{eq:upper-degree}
 d_j^+(w)=\tfrac13\partial_jP^+(w)
         =\alpha+O_{k_0,L}(m^{-2}+\|w-w_*\|).
\end{equation}
Euler's identity for the cubic $P_0$ gives $\partial_jP_0(w)=3P_0(w)+DP_0(w)[e_j-w]$. Apply stationarity at $w_*$ and the bounded tangent Hessian from \cref{d3:lem:mass}.

The same estimate holds for a vertex of any given role in a raw model. Two further data vertices occur with probability $O_{k_0}(m^{-2})$. With just one further datum the only possible loss is on a cross pair, whose $2L$ omitted marker roles are determined before sampling the marker. This costs $O(X_{\rm tot}L/m)$. On $b$ vertices sampling without replacement costs an additional $O(1/b)$, also if we exclude a fixed number of positions, with the constant then depending on that number.

Put $\theta=m^{-3/2}$.

\begin{lemma}\label{d3:lem:core}
For every fixed integer $a\ge1$ there exists $N_0$ such that for $N\ge N_0$ every sufficiently large $H\in\HH^{(N)}$ with
\[
 p(H)\ge\alpha-m^{-3},\qquad
 \delta_1(H)\ge(\alpha-\theta)\binom{|V(H)|-1}{2}
\]
has a partition into named roles such that each set of at most $a$ vertices admits a presentation respecting these roles. The presentations may depend on the set.
\end{lemma}

\begin{proof}
For distinct vertices $u,v$ of a triple system $G$ on $b\ge4$ vertices, restrict both links to $V(G)\setminus\{u,v\}$ and put
\[
                 d_G(u,v)\coloneqq
                 \frac{|L_G(u)\triangle L_G(v)|}{\binom{b-2}{2}} .
\]
Call $G$ \emph{good} if $b\ge m^5$, its density is at least $\alpha-3m^{-3}$ and its normalized minimum degree is at least $\alpha-3\theta$. We show that in any presentation of a good graph,
\begin{equation}\label{eq:link-dist}
 d_G(u,v)\le 1/(5m)\quad\text{in the same role},\qquad
 d_G(u,v)\ge 1/m\quad\text{in different roles}.
\end{equation}
Here the implicit constants may depend on $k_0,L$.

In fact we only need that each role is independent in $G$ and that $G$ is contained in the blow-up of $T^+$ on these roles. Write $w=(x,y)$ for their proportions. Independence and the missing density $O(1/m)$ give $\max_j w_j=o(1)$, hence $X_{\rm tot}=o(1)$. An edge through a marker of role $j$ must avoid any further vertex of that role. A vertex of data role $i$ cannot be extended by a second vertex of $i$ and a marker. Thus the minimum degree bound gives
\[
 \max\{2y_j-y_j^2,2x_iY\}\le1-\alpha+3\theta+O(1/b)=3/m+O(m^{-3/2}).
\]
Consequently $\max_j w_j\le2/m$ and $\|w\|^2\le2/m$. Since
$p(G)\le P^+(w)+O(1/b)=P_0(w)+O(m^{-3})$, \cref{d3:lem:mass} gives $\|w-w_*\|^2=O(m^{-3})$. In particular
\begin{equation}\label{eq:coarse}
 y_j=1/m+O(m^{-3/2}),\qquad x_i=1/(2m)+O(m^{-3/2}).
\end{equation}
All roles occur. By \eqref{eq:upper-degree} and the minimum degree bound, the link at each vertex misses only an $O(m^{-3/2})$ fraction of all pairs relative to $T^+$. Thus we may compare links in $T^+$ at this cost. They coincide for vertices in the same role.

For a vertex in a marker role, the forbidden pairs of distinct marker roles form a star. For a data vertex they form its perfect matching. Any two different roles thus have at least $m$ pairs in the symmetric difference of their forbidden sets. Indeed, two stars differ on $2m-4$ pairs, a star and a matching on $3m/2-3$, and the matchings are edge-disjoint. Each such pair of roles contributes $2/m^2+O(m^{-5/2})$ by \eqref{eq:coarse}, even after excluding $u,v$. This proves \eqref{eq:link-dist}.

Put $B\coloneqq m+k_0+(m+k_0)!\,a$. We claim that every set of at most $B$ vertices of $H$ extends to an $N$-set $U$ for which $H[U]$ is good and
\[
                  |d_{H[U]}(u,v)-d_H(u,v)|<1/(10m)
                  \qquad(u,v\in U,\ u\ne v).
\]
Complete the set uniformly at random. For a degree or link distance condition on the vertex or pair in question. The expectations differ from the host values by $O((B+1)/N)$, the fraction of trials meeting a prescribed or conditioned vertex. Replacing one random vertex changes the density, a normalized degree or a link distance by at most $3/N$, $2/(N-1)$ or $2/(N-2)$, respectively. Coupling two next choices by a transposition gives the same bounds on the exposure martingale differences. Azuma's inequality~\cite{azuma} and a union bound over positions and pairs now give failure probability $O(N^2\exp(-cN/m^6))<1$ for large $N$.

Since $\alpha-3\theta>1-4/m$, the definition of $\F_N$ ensures that $H[U]$ has a presentation. Now put $u\sim v$ in $H$ if $u=v$ or $d_H(u,v)<1/(2m)$. By \eqref{eq:link-dist}, on every such $U$ this is precisely equality of roles in any presentation. Extending three vertices at a time proves transitivity. One such $U$ meets $m+k_0$ classes by \eqref{eq:coarse}, and there cannot be more, since we could extend $m+k_0+1$ representatives at once.

Fix a representative of each class. If every naming failed, choose for each naming a set of at most $a$ vertices admitting no presentation with those names. The union of these sets and the representatives has size at most $B$. Extend it as above. A presentation on the extension assigns names to all classes via the representatives and restricts to a presentation of the offending set for that naming, a contradiction.
\end{proof}

\subsection{The Tur\'an density and stability}\label{d3:sec:limit}

Fix a nonhalting machine and apply \cref{d3:lem:core} with $a=10(m+1)k_0^2(h_0+4)^2$ and fix $N\ge N_0$. This allows $k_0(h_0+4)$ data vertices with $m$ marker witnesses per pair, as well as the three representatives per role needed in \cref{d3:sec:decoder}. In particular $N$ is independent of the Taylor order.

The blank model gives $\pi(\F_N)\ge\alpha$. Consider any sequence $H\in\HH^{(N)}$ with $v=|V(H)|\to\infty$ and $p(H)\to\alpha-\delta$, where $\delta<\min\{\theta/2,m^{-3}\}$. We do not yet assume $\delta\ge0$. Form the core as in \cref{sec:degree}, with $\theta=m^{-3/2}$. By \eqref{eq:pruned} it has linear size and $p_c\ge p(H)>\alpha-m^{-3}$ for large $v$. Apply \cref{d3:lem:core}. Testing three vertices at a time shows that every role is independent and the core lies in the blow-up of $T^+$. Hence \eqref{eq:coarse} holds and $w$ lies in the region of \cref{d3:lem:local}.

At each cross pair choose one marker block in each half containing no vertex that completes the pair to an edge. Such a block exists, since one completion per block in a half would contradict \cref{d3:lem:core}. Call the pair \emph{declared} if both choices are unique and \emph{erased} otherwise. For a declared pair one witness edge in each remaining block forces the two colors. The key difference gives the pair symbol, both unary symbols and any designated digit.

For the \emph{reference data} retain the pair symbol and keys on declared pairs. Read each unary symbol and digit from any declared pair supplying it. Two readings agree by testing their witnesses together. Use fixed defaults for erased pairs and missing readings, choosing a valid sublabel for incomplete or out-of-range digits. On declared pairs this preserves the signs, which do not use sublabels.

Whenever a sample meets every data role and all its cross pairs are declared, the reference data are valid, the keys are correct and every actual data edge obeys the reference rule. Indeed, to check a validity test, a pair of keys or an edge, take the vertices involved and one representative of each data role so that every digit can be read. Add the marker witnesses for every cross pair among them. This fits within $a$, so a presentation forces all these readings simultaneously. This argument works even for samples larger than $N$, since different tests may use different orders of the latent cells.

Thus the reference data satisfy the hypothesis of \cref{sec:erasures}. To decide which core triples are \emph{permitted}, use the chosen omissions on triples meeting the markers and the reference rule on data triples. Let $\mu$ be the number of missing permitted triples divided by the number of core triples. Then
\begin{equation}\label{eq:erased-pairs}
                        \lambda\le C_{k_0}m^3\mu/L.
\end{equation}
Indeed, each erased pair misses an extra block of $L$ marker roles. By \eqref{eq:coarse} each marker role has proportion at least $1/(2m)$ and each data role at least $1/(3m)$. Constants indexed by $k_0$ are independent of the alphabet, $L$ and $Q$.

For a uniform $h$-set in $H$ let $\mathcal E_h$ be the event that it meets a deleted vertex or its reference records fail to give a complete model of the induced graph. For fixed $h$,
\begin{equation}\label{eq:sample-defect}
       \Pr(\mathcal E_h)\le h\beta+\binom h3\mu+O_{k_0,h}(\lambda).
\end{equation}
The first two terms cover deleted vertices and missing permitted triples. Conditional on the roles of a core sample, add one fresh uniform vertex per data role. The probability of an erased pair is $O_{k_0,h}(\lambda)$ by a union bound. Otherwise all records are valid, the keys are correct, the omissions agree and every actual triple obeys the rule.

Three data vertices occur with probability $O_{k_0}(m^{-3})$. Conditional on their roles, a violation requires an erased pair in the enlarged sample. Thus the density of actual data edges violating the reference rule is $O_{k_0}(m^{-3}\lambda)=O_{k_0}(\mu/L)$ by \eqref{eq:erased-pairs}.

Keep the roles fixed and change the records. Let $\omega$ be the sum of the fractions of changed vertex records in each data role and changed pair records in each pair of opposite roles. We allow a change of omitted blocks alone to count as a pair change. The absolute value of the \emph{signed} density change is at most
\[
                         C_{k_0}m^{-3}\omega.
\]
Indeed, three data vertices contribute $O_{k_0}(m^{-3})\omega$ by a union bound. For a cross pair both omitted sets have size $2L$, so their masses differ by at most $4L\max_j|y_j-Y/m|\le1/m$ by \eqref{eq:coarse} for $m$ sufficiently large in terms of $L$. Multiply by $O_{k_0}(m^{-2})\omega$ for the affected pairs. After excluding a fixed number of vertices, the same bound holds for large cores with both $\omega$ and the role proportions computed on the remaining vertices.

The chosen and reference omissions agree on declared pairs, so switching to the reference omissions costs at most $C_{k_0}m^{-3}\lambda$. Together with the bound on violating data edges, this shows that the reference density minus $p_c$ is at least
\begin{equation}\label{eq:reference-gain}
                         (1-C_{k_0}/L)\mu .
\end{equation}

Pass to a subsequence on which the role proportions, defects, $\beta$, $p_c$ and reference data statistics converge. Keep the same notation for their limits. The reference density tends to $p_{\rm raw}$ since every role has linear size. In \cref{d3:lem:local} the error $8x_*^3 C_0\lambda/M$ is at most $C_{k_0}C_0\mu/(ML)$ by \eqref{eq:erased-pairs} and $m^3x_*^3=O(1)$. Choose $L$ sufficiently large, also meeting the requirement of \cref{d3:lem:gain} below, and then $Q$ sufficiently large. Since $C_0$ is independent of $Q$, at least $\mu/2$ of the gain in \eqref{eq:reference-gain} remains. Hence
\begin{equation}\label{eq:coredeficit}
 \alpha-p_c\ge \|w-w_*\|^2+Z_2+\tfrac12 C_2+\frac{x_*^3}{2Q}D+\tfrac12\mu .
\end{equation}

In the limit \eqref{eq:pruned} and \eqref{eq:coredeficit} give $\delta\ge\theta\beta+(1-\beta)^3(\alpha-p_c)\ge0$. Taking an extremal sequence gives $\pi(\F_N)=\alpha$. Moreover, $\beta\le\delta/\theta<1/2$, so $\alpha-p_c\le8\delta$. Thus \eqref{eq:coredeficit} and \eqref{eq:erased-pairs} give
\begin{equation}\label{eq:stability-defects}
 \beta+\mu+\lambda+D+\|w-w_*\|^2+Z_2+C_2=O_m(\delta),
\end{equation}
where the constant may depend on the fixed construction parameters. By \cref{act:lem:true,d3:lem:protocol},
$X=O_m(\delta^{1/78})$ and $c^2=O_m(\delta)$. At $\delta=0$ all original fields are blank in the limit by \eqref{blank:bound}. Since these conclusions hold on every convergent subsequence, along every sequence with $p(H)\to\alpha$ we have
\begin{equation}\label{d3:eq:near}
 \beta+\mu\to0,\qquad w\to w_*,\qquad D,\lambda,X,q,b,c\to0.
\end{equation}

It remains to identify the extremal limit. Let $T_*$ have one vertex of mass $y_*$ for each marker role and one vertex of mass $x_*/M$ for each pair $(i,s)$ of a data role and a sublabel. Use the edge rule of \cref{d3:sec:code} with the original fields blank and the keys determined by the two sublabels. No edge can contain a part twice. This is immediate for triples meeting the markers. On one data side a repeated role requires distinct sublabels since the reward vanishes. In a triple of data vertices meeting both sides, two vertices in the same part would have the same comparison pair and color as seen from the center. Thus $T_*$ is a simple triple system on $m+k_0M=m+80Q^2$ vertices. Its blow-ups are allowed and the given weights attain $\alpha$.

Every pair of vertices of $T_*$ lies in at least two edges, as required in \cref{prop:encoding}. Two markers, or a marker and a datum, have $m-2$ marker completions. Two data vertices in different roles have at least $m-2L$. In the same role they have different sublabels, so every vertex in another role on that side completes the pair. All weights are positive.

\begin{proposition}\label{edit}
Let $T_*(v)$ be a blow-up with the prescribed sizes rounded to within one vertex per part. Write $d_{\rm ed}$ for the minimum size of the symmetric difference over all bijections, divided by $\binom v3$. Uniformly over all $v$-vertex $H\in\HH^{(N)}$,
\[
 d_{\rm ed}(H,T_*(v))\le C_m\bigl(\max\{0,\alpha-p(H)\}\bigr)^{1/78}+o(1),
\]
where $C_m$ may depend on the fixed construction parameters. In particular the extremal limit is unique.
\end{proposition}
\begin{proof}
It suffices by compactness to bound the limiting distance along sequences with $p(H)\to\alpha-\delta$ for small $\delta$, increasing $C_m$ for larger deficits. Pass to a convergent subsequence as above.

By \eqref{eq:sample-defect} with $h=3$, the limiting edit distance from the core to the reference model is $O_m(\delta)$. By \eqref{eq:stability-defects}, $C_2=O_m(\delta)$ and $\|w-w_*\|=O_m(\sqrt\delta)$. Since each $S_i$ is bounded below in terms of $m$, we have $x_{i,s}=x_*/M+O_m(\sqrt\delta)$ and $y_j=y_*+O_m(\sqrt\delta)$.

By \eqref{blank:bound} the original fields are blank except on proportions $O_m(\delta^{1/78})$. To check the two keys of a reference pair, add one vertex in each data role. The keys are correct unless an erased pair occurs, an event of probability $O_m(\delta)$. Thus making the fields blank and recomputing signs and keys changes at most an $O_m(\delta^{1/78})$ fraction of the triples.

Finally reinsert the deleted vertices and adjust the part sizes to the prescribed rounding. This moves at most an $O_m(\beta+\sqrt\delta)+o(1)$ fraction of the vertices and costs at most three times this fraction in edit distance. This proves the bound. For $\delta=0$ the probability that a fixed sample meets a changed triple tends to zero, which proves uniqueness.
\end{proof}

\section{Taylor approximations without a finite proof}\label{sec:uncolored}

Fix a nonhalting machine and $n\ge2$. To finish \cref{prop:encoding} we lift the identity \eqref{d3:eq:rawid} to the uncolored algebra. Reading roles and records from common roots suffices for the squares in $S$. For a power such as $X^n$ in $T$, we need a separate set of roots for each factor to obtain an element of $I^n$.

Changing roots can change a reading, and a faulty reading can make $E_n$ nonzero. As in \cref{sec:degree}, we compare predicted and actual edges. The gain in \cref{d3:sec:gain} must dominate both errors even when a single triple is missing.

\subsection{Recovering the data}\label{d3:sec:decoder}

A \emph{frame} $A$ consists of three disjoint ordered blocks, each with one representative of every role. In each block require all triples of markers and all triples through a datum of role $i$ and a marker pair outside $M_i$. Let $R_A$ indicate success and put $R\coloneqq[R_A]$.

In a complete model each successful block has the displayed roles. Indeed, the displayed markers form a clique of order $m>2k_0$, so some are markers since every data role is independent. The presence of a marker forces all data vertices in the clique to have distinct roles. Thus the clique has at least $m-k_0>m/2$ markers of distinct roles, meeting every perfect matching in a pair. This excludes all data vertices from the clique. A displayed datum cannot be a marker either, since some required triple uses it together with the representative of its marker role. The permutation of marker roles therefore takes each displayed omitted matching onto the actual one, by equality of sizes. Rigidity in \cref{d3:sec:core} forces the identity.

On success each block votes for the role of a fresh vertex using its incidences with pairs of marker representatives. A marker role $j$ predicts all pairs avoiding $j$, and a data role $i$ predicts all pairs outside $M_i$. The block votes for a role minimizing the number of missing predicted edges. Use the majority of the three votes, with fixed defaults for ties or failures. Write $w_A$ for the rooted role probabilities.

For a pair in opposite data roles, each block looks in each marker half for a unique group of $L$ representatives giving no edge. We use fixed defaults on ambiguous or invalid readings. The two groups give the directed colors. The key difference gives the pair symbol, both unary symbols and any designated digit. To read the unary symbol and sublabel of a single vertex, use its pairs with the opposite data representatives in the block, which supply all three digits. Take separate majorities for the vertex record (unary symbol and sublabel) and the pair record (pair symbol and keys). Compute signs from the recovered symbols. These rules give raw data and commute with restriction to any subset of the fresh positions. In a complete model every successful frame reads all records correctly.

Consider a sequence of allowed $H$ of growing orders with $p(H)\to\alpha$. Use the core and the reference records of \cref{d3:sec:limit}, and write
\[
    \Delta\coloneqq\beta+\mu=o(1),\qquad
    \rho\coloneqq(x_*^{k_0}y_*^m)^3.
\]
As in \eqref{eq:pruned-gain}, all $o(\Delta)$ errors vanish when $\Delta=0$. Constants indexed by $k_0$ are independent of $L,Q$ and the alphabet. The rigidity argument applies to every block in the core by \cref{d3:lem:core}. A random frame meets a deleted vertex or a missing triple counted by $\mu$ with probability $o(1)$. Hence $R(H)=\rho+o(1)$.

On success let $e_A$ be the fraction of core vertices outside $A$ assigned a wrong role. Supplying the true roles, let $j_A$ sum the error probabilities for vertex records in each data role and pair records in each pair of opposite roles. Use uniform samples of the prescribed roles outside $A$ and compare with the reference records. Set $e_A=j_A=0$ on failure.

\begin{lemma}\label{d3:lem:errors}
Along every such sequence,
\begin{align}
 \E_A R_A e_A &\le \rho C_{k_0}m\mu+o(\Delta),\label{d3:eq:roleerr}\\
 \E_A R_A j_A &\le \rho C_{k_0}m^3\mu/L+o(\Delta).\label{d3:eq:dataerr}
\end{align}
\end{lemma}
\begin{proof}
For frames in the core require the displayed roles and drop the edge tests. This gives an upper bound with a factor $\rho+o(1)$. Conditional on these roles the representatives are uniform within each role. Excluding the frame from subsequent samples costs a factor $1+o(1)$ in upper bounds.

At a uniform core vertex, one block misses in expectation at most $Cm^2\mu$ pairs predicted by the true role. Indeed, sum the missing triples over marker pairs, using that each marker role has proportion at least $1/(2m)$. Each wrong role predicts at least $m/2-2$ forbidden pairs since the forbidden sets are stars or disjoint perfect matchings. To lose the vote the true role must therefore miss at least this many pairs. Markov's inequality bounds the error probability by $Cm\mu$.

For a uniform pair in prescribed opposite roles a block misses in expectation at most $C_{k_0}m^3\mu$ permitted marker incidences. Here we sum over marker roles and divide each missing count by the product of three class sizes, each at least a $1/(3m)$ fraction of the core. With fewer than $L$ misses, every group outside the two chosen omissions gives an edge. The pair is therefore declared and the block reads both colors correctly. For a vertex record each queried pair is marginally uniform in its roles. If all these readings succeed, the symbol and all three digits agree with the reference. Summing over the bounded list of queries and three blocks proves both estimates for frames in the core.

With one deleted position the two intact blocks suffice if both read correctly. Requiring their displayed roles gives the same bounds with an additional factor $O_m(\beta)$, hence a contribution $O_m(\beta\mu)=o(\Delta)$. Two deleted positions cost $O_m(\beta^2)$.
\end{proof}

While \cref{d3:lem:errors} controls individual errors, \eqref{eq:label-change} and the separation of roots require a bound on two simultaneous errors. This is why we use three blocks.

Take any fixed number of disjoint frames. Call a list $J$ of fresh positions \emph{faulty} if the event $\mathcal E_{|J|}$ of \eqref{eq:sample-defect} occurs on $J$ or some successful frame reads a role or record on $J$ differently from the reference. A faulty list remains faulty on enlargement, since complete models and correct readings restrict to subsets. A fixed list is faulty with probability $O(\Delta)$, and two disjoint lists are both faulty with probability $O(\Delta^2)$.

If $J\cup B$ has no defect for a block $B$ of a successful frame, its reference records give a complete model. Rigidity fixes the roles on $B$, so this block reads $J$ correctly, first for roles and then for records. Two such blocks force a correct majority. Thus a faulty $J$ either has a defect itself or admits at least two choices of $B$ witnessing a defect on $J\cup B$.

For two lists we can therefore use distinct witnessing blocks, even for the same frame. Dropping the success tests leaves two defects on disjoint positions. For each of the boundedly many choices, apply \eqref{eq:sample-defect} to independent samples and condition on disjointness at a cost of $1+O(1/|V(H)|)$. This gives $O(\Delta^2)$ for two lists and similarly $O(\Delta)$ for one.

In particular, let $F$ be a bounded function of the frames and some fresh positions, vanishing unless the required frames succeed and the list of these positions is faulty. Let $G$ be a fixed bounded function of the roles and records on further positions, using a required frame only to read them. Suppose its mean on the reference records is $g+o(1)$. Then
\begin{equation}\label{eq:faulty-list}
                     \E(FG)=g\,\E F+o(\Delta).
\end{equation}
Replacing $G$ by its reference reading (zero on lists meeting a deleted vertex) costs $O(\Delta^2)$. Expose its positions last. Excluding the previously used vertices changes the reference mean by $O(1/|V(H)|)$ uniformly, and $\E|F|=O(\Delta)$.

\subsection{Comparing the predicted and actual triples}\label{d3:sec:gain}

Let $p_{\rm pred}$ be the predicted edge density, including the reward. For integers $t\ge0$ put $P_t(w)=P(w)^t$, where $P(w)=\prod_{i\text{ a data role}}x_i$.

\begin{lemma}\label{d3:lem:gain}
Choose $L$ sufficiently large in terms of $k_0$ and then $Q$ sufficiently large. For every fixed $P_t$ there is a $\gamma_t>0$ such that along every near-extremal sequence we eventually have
\[
        J_t\coloneqq [R_A P_t(w_A)(p_{\rm pred}-p)]\ge\gamma_t\Delta .
\]
The probability of success and a wrong prediction is $O_m(\Delta)$. The same conclusions hold for any fixed monomial in place of $P_t$, with $L,Q$ independent of the monomial.
\end{lemma}
\begin{proof}
A wrong prediction on success requires a faulty triple. This gives the absolute bound, and \eqref{eq:faulty-list} applied to the extra role tests gives $J_t=P_t(w_*)J_0+o(\Delta)$. Since $P_t(w_*)>0$, it suffices to estimate $J_0$.

Temporarily give the core vertices their true roles. On core triples use the reference records, so the gain is bounded below by \eqref{eq:reference-gain} and the absolute discrepancy is $O_m(\Delta)$ by \eqref{eq:sample-defect}. On triples through one deleted vertex use the recovered records. Whatever role is assigned to that vertex, \eqref{eq:upper-degree} and $w\to w_*$ give predicted degree at least $\alpha-O_{k_0,L}(m^{-2})-o(1)\ge\alpha-\theta/4$ into the core outside the frame. Thus \eqref{eq:pruned-gain} applies with $r=3$.

Switching to recovered records on core triples, still with true roles, costs at most $C_{k_0}m^{-3}j_A$ by the signed estimate preceding \eqref{eq:reference-gain}. Here the sign matters. Changing a record may replace a block of $L$ omitted marker roles by another such block, and only the difference of their masses enters the density change. By \eqref{d3:eq:dataerr} the expected loss is at most $\rho C_{k_0}\mu/L+o(\Delta)$.

Finally switch to the recovered roles, recomputing the affected records. A wrong role on success or a deleted vertex gives a faulty singleton. By \cref{d3:sec:decoder} the exceptional queries in \eqref{eq:label-change} thus have probability $O_m(\Delta^2)$. Fix the frame and one misclassified vertex. With either role its predicted degree into the remaining core with true roles is $\alpha+O_{k_0,L}(m^{-2})+o(1)$ by \eqref{eq:upper-degree}. Indeed, the frame and a cross pair determine the omitted blocks before we sample a marker. Taking $\xi=O_{k_0,L}(m^{-2})+o(1)$ and $e=\E_A R_A e_A$ in \eqref{eq:label-change}, we see from \eqref{d3:eq:roleerr} that the expected loss is at most $\rho C_{k_0,L}\mu/m+o(\Delta)$. Combining the estimates gives
\[
 J_0\ge \rho\left(\big(1-C_{k_0}/L-C_{k_0,L}/m\big)\mu+
                         \tfrac32\theta\beta\right)-o(\Delta).
\]
Choose $L$ so that $C_{k_0}/L<1/4$, then $Q$ so that $C_{k_0,L}/m<1/4$, recalling that $m=2LQ$.
\end{proof}

\subsection{Lifting certificates and separating the roots}\label{d3:sec:lift}

A \emph{row} consists of one fresh position for each data role. Pad a data statistic $b$ to $h$ rows by adding unused positions. Given $A$, let $\widehat b_A$ evaluate $b$ on the recovered records if the decoded roles match the prescribed ones, even at unused positions, and return zero otherwise. In products we assign disjoint positions outside shared roots before averaging over permutations within roles.

\begin{lemma}[Lifting data certificates]\label{lem:data-lift}
Fix finitely many coefficient identities in the polynomial data algebra of \cref{d3:sec:mass} and representatives of their terms and certificates. For all sufficiently large integers $t$, the linear rule
\begin{equation}\label{eq:lift-rule}
                 a(w)b\ \longmapsto\ a(w_A)P(w_A)^{t-h}\widehat b_A
\end{equation}
preserves these identities on successful frames. Multiplying by $R_A$ and averaging sends each certificate into $\C$.
\end{lemma}
\begin{proof}
Adding an unused row multiplies $\widehat b_A$ by $P(w_A)$ since decoding commutes with restriction. Thus \eqref{eq:lift-rule} is unchanged. Extend all terms to $t$ rows where the coefficient identities hold. The role tests are now common to all terms. When they pass, the identities hold on the recovered records. Polynomial factors use separate fresh positions, with $\sum_i(w_A)_i=1$. No division by role masses is needed.

In \eqref{eq:polynomial-data} pad the common roots $B$ to $k$ rows and each extension to $d$ rows. Let $\chi_{A,B}$ test the root roles and $\widehat u_{j,A,B}$ test the free roles and read $u_j$. Counting the roots once and the free rows twice gives the averaged image
\[
 \left[R_A\chi_{A,B}\, w_A^\nu P_{t-k-2d}(w_A)
       \left(\sum_j p_j(w_A)\widehat u_{j,A,B}\right)^2\right].
\]
For $t\ge k+2d$, evaluate the $p_j$ within each copy and pad to a common free order. Expose all outside role tests as roots and split over joint types to obtain flag squares. This also allows any extra monomial weight in $w_A$.
\end{proof}

Apply \cref{lem:data-lift} to \eqref{d3:eq:rawid}, choosing $t$ after fixing the disjoint representations below. For a data role occurring $j$ times in a triple, keep the $j$ positions where we read its records. The $t-j$ unused positions and the $j$ tests from its mass factor give exactly $t$ additional role tests. Marker roles need only their mass factors. Summing over the ordered roles shows that $p_{\rm raw}$ maps to $P_t(w_A)p_{\rm pred}$.

Put $R_t=[R_A P_t(w_A)]$ and denote the averaged image of $S$ by $\widehat S\in\C$. Each summand of $T$ gives a term $[R_A Y_{\nu,A}Z_{\nu,A}^n]$. For $(w_i-w_{*,i})^n$ a trial $Z_{\nu,A}$ tests for role $i$ and subtracts $w_{*,i}$. For $X^n$ it tests for an active vertex of role $A_0$. Each trial uses one position. All padding and remaining factors go into $Y_{\nu,A}$ on other positions. The reference means of the two kinds of trials are $w_i-w_{*,i}+o(1)$ and $x_{A_0}X+o(1)$, respectively, both tending to zero by \eqref{d3:eq:near}. Since successful frames read $W_*$ exactly,
\[
            Z_\nu\coloneqq[R_A Z_{\nu,A}]\in I,\qquad R_t(W_*)=\rho P_t(w_*).
\]

Although the trials use distinct positions, they still share $A$. Thus the rooted power need not give an element of $I^n$ after averaging. To separate the trials take disjoint frames $A,A_1,\ldots,A_n$ and require success on all of them. This multiplies the averaged identity by $R^n$. Keep $Y_{\nu,A}$ on $A$ and read trial $i$ from $A_i$. The resulting term is exactly $[R_A Y_{\nu,A}]Z_\nu^n$ by the disjoint product rule. Since the averaged image of $\alpha-p_{\rm raw}$ is $R_t f-J_t$, we obtain
\begin{equation}\label{d3:eq:last}
          R^n R_t f=R^n \widehat S+\sum_\nu [R_A Y_{\nu,A}]Z_\nu^n+E.
\end{equation}
We show that $E=R^nJ_t+o(\Delta)$ along every near-extremal sequence. There are two contributions to $E-R^nJ_t$.

The first is the sum over $\nu$ of
\[
       R^n[R_A Y_{\nu,A}Z_{\nu,A}^n]-[R_A Y_{\nu,A}]Z_\nu^n .
\]
Use the same positions in both products and let $z_i,z_i'$ be the readings of trial $i$ by $A,A_i$, respectively. The difference of the trial products is
\[
 \prod_{i=1}^n z_i-\prod_{i=1}^n z_i'
     =\sum_{i=1}^n\left(\prod_{j<i}z_j'\right)(z_i-z_i')
                      \left(\prod_{j>i}z_j\right).
\]
In the $i$th summand a nonzero difference requires a fault at position $i$. Since $n\ge2$, take any other trial as $G$ in \eqref{eq:faulty-list}, leaving its position unexposed. Put all remaining factors, including $Y_{\nu,A}$ and the success indicators, in $F$. Replacing $G$ by its reference reading costs $O(\Delta^2)$, since a change requires a second fault on a disjoint list. The reference mean tends to zero whichever frame reads the trial, so the remaining contribution is $o(1)\E|F|=o(\Delta)$ in absolute value.

The second contribution is $R^n$ times the averaged image of the last term in \eqref{d3:eq:rawid}. Use separate rows for $c+c_n$ and $E_n$. Represent $E_n$ at an order where its coefficients vanish on valid data, so a nonzero reading requires a faulty list. Leave the $h_c$ rows for $c+c_n$ until last. Including their role tests, the reference mean is $P(w)^{h_c}(c+c_n)+o(1)=o(1)$ by \eqref{d3:eq:near} and \eqref{d3:eq:datavar}, since $c_n\in\mathcal U$. Again \eqref{eq:faulty-list} gives $o(\Delta)$.

Expose the sample for $J_t$ first. Excluding these finitely many positions changes the success probability of the other $n$ frames by $O(1/|V(H)|)$, so it is $\rho^n+o(1)$ uniformly. By the absolute bound in \cref{d3:lem:gain}, $E=\rho^nJ_t+o(\Delta)\ge\gamma'_t\Delta$ eventually for some $\gamma'_t>0$.

On complete models all successful frames agree, $E_n$ vanishes and the prediction is correct. Thus $E$ vanishes there coefficientwise at a sufficiently large common order $h$. Let $B$ indicate that the $h$-sample is not a complete model. Then $|E|\le CB$ coefficientwise and $B(H)\le\Pr(\mathcal E_h)=O_{m,h}(\Delta)$ by \eqref{eq:sample-defect}. Hence $E\ge2\gamma B$ on all sufficiently large allowed hosts with $p>\alpha-\eta$ for some $\gamma,\eta>0$, since otherwise a contradicting near-extremal sequence would exist. Apply \eqref{eq:extend-gain} with $s=n$ and add back $\gamma B\in\C$. Since $f\in I$, this gives $E\in\C+I^n$.

Since $Z_\nu\in I$ and $R^n\widehat S\in\C$, \eqref{d3:eq:last} now gives $Uf\in\C+I^n$ for $U\coloneqq R^nR_t$. We have $U(W_*)=\rho^{n+1}P_t(w_*)>0$. For the Taylor polynomial $\psi$ of degree $n-1$ of $z^{-1/2}$ at $U(W_*)$ we have $1-U\psi(U)^2\in I^n$, giving
\[
                f=\psi(U)^2\,Uf+\big(1-U\psi(U)^2\big)f\in\C+I^n.
\]
The machine fixes the alphabet and $C_0$. Choose $L$ large enough for \eqref{eq:coredeficit} and \cref{d3:lem:gain}, then $Q$ sufficiently large with $12\mid 2LQ$, and finally $N$ by \cref{d3:lem:core}. This fixes $\F_N$ before $n$ is chosen. The case $n=1$ follows by inclusion. This completes the proof of \cref{prop:encoding} and hence of \cref{thm:negative}.

\begin{remark}
Forbidding one more connected triple system can make a finite proof possible without changing the density or the unique extremal limit. Take $\F$ from \cref{thm:negative} and put $T=T_*$. The subgraphs of blow-ups of $T$, called $T$-colorable triple systems, form a hereditary class with limiting maximum $\alpha$. Every member satisfies the containment required by degree stability. Pair coverage makes $T$ reduced, and every optimal weighting has full support as observed at the start of \cref{sec:encoding}. Thus \cref{sec:degree} gives a certificate on this class at some finite order $h$.

Starting with $\F$, forbid the connected triple systems on at most $h$ vertices that are not $T$-colorable, one at a time. At the end every allowed $h$-vertex triple system can be colored component by component, so the certificate holds coefficientwise at order $h$. All blow-ups of $T$ remain allowed throughout, preserving the density, uniqueness and edit stability. Restriction preserves certificates and sends $I^n$ into the corresponding ideal power, so agreement to every prescribed order persists as well. By \cref{thm:negative} there is no finite proof at the start. The first addition for which one exists gives the claimed example.
\end{remark}

\subsection{Quantitative stability and finite certificates}\label{sec:quantitative}

We now show that the exponent in \cref{edit} is sharp. We vary the quota in each cell of the same infinite computation. Leaving all quotas empty gives a polynomial path through $W_*$, while filling them as far as possible gives the smallest deficit for each fixed active proportion in this family.

Keep the masses $w_*$ and independent uniform sublabels. For $0<t\le1/2$ use the actual infinite computation with all steps present and no end. Give cell $i$ mass $p_i=2^{-i-1}t$ in each computation role, leaving the remaining $1-t$ inactive. There are no marks or flows. Give each start clock in $A_2$ a signal with probability $2t^{25}$, so $q=t^{26}$. Use the chain of \cref{gates} with $\Pr(G_j)=t^j$ for $1\le j\le26$ and $c=0$.

For $0\le h_i\le p_i$ give each clock in cell $i$ of $A_0$ the quota bit with probability $h_i/p_i$, independently of its sublabel. Every finite restriction is valid, so we obtain an allowed limit $W_h(t)$ by the variance argument in \cref{act:lem:true}. Let $g$ test that a frame succeeds and that one further position is read as active in $A_0$. Successful frames read every record correctly, whence
\[
                      g(W_h(t))-g(W_*)=\rho x_*t .
\]
Only the quota comparison at a clock of $B_1$ contributes to $D$. For a comparison with residual $d(a)$ the two sign masses are $x_*(1\pm d(a))$, each spread uniformly over $Q/2$ keys. Hence $Z_2=4x_*^3D/Q$. All $d_{i,\ell}$ and $\zeta_{i,s}$ vanish and there is no reward, so \eqref{d3:eq:countmass} gives
\[
           f(W_h(t))=\frac{12x_*^3}{Q}\,D,\qquad
           D=\sum_{i\ge0}p_i(q-h_i)^2 .
\]

First take $h_i=0$ for all $i$. Write $W(t)$ for this limit and set $W(0)=W_*$. Then $D=tq^2=t^{53}$. Every local statistic is polynomial in $t$. Indeed, first draw potential cell indices independently with probabilities $2^{-i-1}$. A fixed sample then uses finitely many Bernoulli trials with parameters polynomial in $t$, independent of the indices. The indices determine which outcomes to use, so averaging over them changes only the coefficients. Since each element of $I$ vanishes at $W(0)$, for $n>53$ any certificate $S$ with $f-S\in I^n$ satisfies
\[
                     S(W(t))\equiv \frac{12x_*^3}{Q}t^{53}\pmod{t^n}.
\]

For fixed $t$ we can minimize the deficit one cell at a time. Taking $h_i=\min\{p_i,q\}$ gives a limit $\widetilde W(t)$ with
\[
                       D=\sum_{p_i<q}p_i(q-p_i)^2 .
\]
The cells with $p_i<q$ have total mass less than $2q$, and one has $q/4\le p_i<q/2$. Hence $q^3/16\le D\le2q^3$, giving a deficit of order $t^{78}$. For $t=2^{-j}$ with $j\ge1$ we have $p_{25j-1}=q$, so
\[
               D=q^3\sum_{r\ge1}2^{-r}(1-2^{-r})^2=\frac{10}{21}t^{78}.
\]

Suppose the edit bound of \cref{edit} holds with exponent $\gamma$. For $u\in I$ represented on $s$ vertices, changing a fraction $\xi$ of the triples changes $u$ by at most $2\|u\|_\infty\binom{s}{3}\xi$, since only samples containing a changed triple contribute. Here $\|u\|_\infty$ is the maximum absolute coefficient at order $s$. As $u(W_*)=0$, we obtain $|u(W)|\le C_u f(W)^\gamma$ on all allowed limits. Taking $u=g-g(W_*)$ and $W=\widetilde W(t)$ gives $\rho x_*t=O(t^{78\gamma})$. Thus $\gamma\le1/78$, as claimed.

For a positive integer $d$ consider the inequality
\begin{equation}\label{eq:numerical-power}
                    u(W)^{2d}\le C_{u,d}f(W)
                    \qquad\text{for every allowed limit }W,
\end{equation}
where the constant may depend on $u$ and $d$. This holds for every $u\in I$ if and only if $d\ge39$. Indeed, \cref{edit} gives the bound for $2d=78$, and $0\le f(W)\le1$ gives all higher powers. Taking $u=g-g(W_*)$ rules out $2d<78$.

In \eqref{eq:transfer-power} degree stability allowed us to certify such a bound starting from a finite proof on the blow-ups. For the family selected in \cref{thm:negative} this fails for every $d\ge39$. Indeed, for each such $d$ there is a $u\in I$, possibly depending on $d$, for which \eqref{eq:numerical-power} holds but
\[
                     af-u^{2d}\notin\C\qquad\text{for every }a\in\A .
\]
Otherwise $-u^{2d}\in\C+f\A$ for all $u\in I$. Since $f\in\C+I^{2d+1}$, \cref{lem:absorb} would give $f\in\C$, contrary to \cref{thm:negative}.

\medskip
\noindent\textbf{Acknowledgments.}
The author was supported by the Excellent Young Scientists Fund (Overseas) of the National Natural Science Foundation of China.

\end{document}